\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array,enumitem,microtype,xcolor,fancyhdr}
\usepackage[textwidth=5.70in,textheight=8.45in,centering,headheight=16pt,headsep=18pt,footskip=27pt]{geometry}
\definecolor{ink}{HTML}{162E46}
\definecolor{sea}{HTML}{00665F}
\definecolor{stone}{HTML}{466172}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,pdfdisplaydoctitle,bookmarksnumbered,bookmarksopen=false]{hyperref}
\hypersetup{pdftitle={Multilinear characteristic sets of matroids},pdfauthor={},pdfsubject={Matroid representation theory},pdfkeywords={matroid, multilinear, characteristic set, entropic, undecidability}}
\pdftrailerid{}
\input{glyphtounicode}\pdfgentounicode=1
\setlist{itemsep=3pt,topsep=6pt,leftmargin=*}
\allowdisplaybreaks[2]
\renewcommand{\sectionmark}[1]{\markboth{Section \thesection}{}}

\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3.3ex \@plus -1ex \@minus -.2ex}{2.1ex \@plus .2ex}{\normalfont\Large\bfseries\color{ink}\raggedright}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-3.1ex\@plus -1ex \@minus -.2ex}{1.35ex \@plus .2ex}{\normalfont\large\bfseries\color{sea}\raggedright}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}

\newcommand{\PP}{\mathcal P}

\newcommand{\FF}{\mathbb F}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ap}{\chi_{\mathrm{ap}}}

\newcommand{\End}{\operatorname{End}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\cE}{\mathcal E}

\newcommand{\Def}{\operatorname{def}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\thispagestyle{empty}
\begingroup
\setlength{\parindent}{0pt}
{\color{sea}\sffamily\bfseries\small MATROID THEORY\quad / \quad COMPUTABILITY}
\hfill{\small 16 December 2026}\par
\vspace{13pt}{\color{sea}\hrule height 1pt}\vspace{22pt}
{\color{ink}\fontsize{26}{31}\selectfont\bfseries
Multilinear characteristic sets\\of matroids\par}
\vspace{22pt}
{\color{sea}\sffamily\bfseries Abstract}\par\medskip
We determine which sets of field characteristics admit a multilinear representation of a finite matroid. If zero is absent, the possible sets are exactly the computably enumerable sets of primes. If zero is present, the positive part is cofinite and every such set occurs. Simple rank-three matroids suffice.\par\medskip
Given an enumerable set $S$ of primes inside a co-enumerable set $T$, we construct one such matroid whose exact characteristics are $S$ and whose approximate characteristics are $T\cup\{0\}$. Over every infinite field of a characteristic in the latter set, every width admits absolute rank error at most one on every subset. Over finite fields the error is at most logarithmic in the width. A rejecting computation gives a positive normalized gap uniform over fields of the rejected characteristic.\par\medskip
A counter computation is expressed by matrix equations. Two parallel lines and a line at infinity implement signed sums of ordered products while controlling all unintended incidences. The same geometry recovers endomorphisms of a finite abelian group from arbitrary entropic representations, determining the bases whose powers occur as alphabet sizes.\par
\vfill
{\color{sea}\hrule height .45pt}\vspace{8pt}
{\small\color{stone}2020 Mathematics Subject Classification\quad
05B35 \enspace 03D25 \enspace 15A03 \enspace 94A17\par}
\endgroup
\clearpage
\markboth{Overview}{}
\begingroup
\small
\tableofcontents
\endgroup

\section{The characteristic problem}\label{sec:intro}

Let $\PP$ be the set of rational primes. Can a single finite matroid admit multilinear representations in infinitely many prime characteristics and fail to admit them in infinitely many others? K\"uhne, Pendavingh and Yashfe raised this question in \cite[Section~5]{KPY}. A concrete answer obtained below is
\[
                    \{p\in\PP:p\equiv1\pmod 4\}.
\]
The choice of a congruence is inessential. There is even one matroid for which no algorithm decides membership of an input prime. The finite ground set and its entire table of ranks are fixed in this assertion.

Here is the convention on representations. If $M$ has ground set $E(M)$ and rank function $r$, a multilinear representation of \emph{width} $d\ge1$ over a field $K$ consists of subspaces $W_i$ of a common finite-dimensional $K$-space satisfying
\begin{equation}\label{eq:exact}
  \dim_K\sum_{i\in B}W_i=d\,r(B)
             \qquad(B\subseteq E(M)).
\end{equation}
Thus loops receive zero and nonloops receive $d$-spaces. Width one gives ordinary representability. Write $\chi(M)$ for the set of characteristics of fields admitting \eqref{eq:exact}, allowing $d$ and the field to vary. Zero denotes characteristic zero throughout. A set is \emph{computably enumerable} (c.e.) if a program can list it, with repetitions and with arbitrarily long delays permitted. Co-enumerability for prime sets refers to complementation in $\PP$.

\begin{theorem}[Classification]\label{th:class}
The sets $\chi(M)$ of finite matroids are precisely the following.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Any c.e.\ subset of $\PP$, including the empty set.
\item $\{0\}\cup S$ for any cofinite subset $S$ of $\PP$.
\end{enumerate}
Every set on the list is realized by a finite simple matroid of rank three, effectively from an enumerator in the first case and a list of excluded primes in the second. At each admitted prime every sufficiently large width can be realized over the prime field itself.
\end{theorem}

The last sentence is a feature of the witnesses constructed here. For example, by Theorem~\ref{th:transfer} below, the system $AB-BA=I$ gives a matroid for which any attainable width in characteristic $p$ must be divisible by $p$, by taking traces after exact recovery. Width $p$ works over an infinite field of that characteristic, using differentiation and multiplication by $x$ on $K[x]/(x^p)$, respectively. These operators satisfy the equation by the product rule, as in the Weyl algebra method of \cite{KPY}. The theorem allows a field of arbitrary cardinality in the negative assertion. A positive-dimensional exact solution over a transcendental extension at a forbidden prime is excluded as well.

\subsection{A second spectrum}

For nonloops use $d$-spaces even when approximation is allowed. Put
\[
 \Def_M(W,d)=\max_{B\subseteq E(M)}
 \left|\dim\sum_{i\in B} W_i-d\,r(B)\right|.
\]
Call this the absolute defect and divide it by $d$ for normalized defect. The set $\ap(M)$ consists of the characteristics in which the infimum of normalized defect is zero. Allowing different fields of the same characteristic for different accuracies gives the same answer as using any one fixed field of that characteristic (Lemma~\ref{lem:field}). In this definition one may require $d$ to go to infinity. Taking direct sums preserves any given normalized defect.

\begin{theorem}[Simultaneous realization]\label{th:joint}
Suppose $S\subseteq T\subseteq\PP$, $S$ is c.e.\ and $\PP\setminus T$ is c.e. From the two programs one can construct a finite simple rank-three matroid $M$ for which
\[
                 \chi(M)=S,\qquad \ap(M)=T\cup\{0\}.
\]
In addition to the prime-field assertion of Theorem~\ref{th:class}, the following hold.
\begin{enumerate}
\item At every characteristic in $\ap(M)$ and over every infinite field of that characteristic, each width $d$ admits defect at most one. All bases are represented exactly.
\item Over every finite field of an admitted approximate characteristic, defect at most $C_M\log(2d)$ is attainable at every width $d$, for an effective constant independent of the field.
\item At each prime outside $T$, a positive rational lower bound on normalized defect uniform over all widths and all fields of that characteristic can be computed from a finite rejection trace.
\end{enumerate}
\end{theorem}

\begin{theorem}[When zero is exact]\label{th:zero}
Among matroids with $0\in\chi(M)$ the possible pairs of sets are exactly
\[
   (\{0\}\cup S,\{0\}\cup T),\qquad
   S\subseteq T\subseteq\PP,\quad \PP\setminus S\text{ finite}.
\]
They occur in rank three with the same width and approximation conclusions, using explicit positive gaps at excluded primes.
\end{theorem}

In particular every set in Theorem~\ref{th:class} can be realized with approximate representations in every characteristic. The simultaneous theorem makes a sufficient assertion when zero is absent from the exact spectrum. We leave open a full characterization of the approximate spectra in that case.

\subsection{Finite alphabets}

Call $M$ \emph{entropic} if there are finite random variables $X_i$ and a constant $\lambda>0$ such that
\[
                  H(X_i:i\in B)=\lambda r(B)
\]
for all subsets $B$. Entropy and logarithms use base two. There is no assumption of linearity, uniformity or even common support in this definition.

\begin{theorem}[Powers of alphabet sizes]\label{th:ent}
For the witnesses of Theorems~\ref{th:joint} and~\ref{th:zero}, every entropic realization has scale $\log q$ for an integer $q>1$, each letter variable is uniform on $q$ letters, and all prime factors of $q$ belong to $S$. For any integer $b\ge2$ the following conditions are equivalent.
\begin{enumerate}
\item There is an entropic realization at scale $\log(b^t)$ for some positive integer $t$.
\item Every prime factor of $b$ belongs to $S$.
\item Such realizations exist for every sufficiently large $t$.
\end{enumerate}
\end{theorem}

The flexibility in the exponent is important. Passing from an incidence configuration to a system of matrix equations preserves the exponent at a given prime. The reverse implication uses sufficiently many field elements to avoid finitely many additional coincidences. Even a matroid with a long line gives an elementary obstruction at small alphabet sizes.

\subsection{Outline of the proof}

We use two independent constructions. The first encodes a counter program by noncommutative polynomial equations over $\ZZ$. The characteristic supplies the input. During the computation a positive mass of starting vectors must continue, with a possible factor of two decrease in dimension at each step. Acceptance allows a finite solution. Infinite continuation forces infinitely many distinct clock values in an exact solution, but stopping a shrinking computation at a final line costs only one rank. Rejection prevents even good approximation.

The second construction takes \emph{arbitrary} such matrix equations to a single simple matroid. It uses a triangular configuration for composition and an alternating cycle for each signed sum. Extra labels let us range over a family of configurations associated with the same matrix solution. Each triple intended to be independent has a nonzero determinant somewhere in this family. Simultaneous avoidance of its zero loci is then possible. The family has enough freedom even for singular and noncommuting input matrices.

For the converse, the two constructions operate in reverse order. Near satisfaction of incidences permits explicit low-rank changes to put the coordinates into a standard form. A finite rejecting computation can then be read using only operations with computable rank losses. For entropy one instead extracts a regular group action, proves the group abelian using two consecutive incidences, and passes to vector spaces on primary layers. Thus the field used in the obstruction need not be present in the data of the original representation.

\section{Relation to earlier work}\label{sec:lit}

\subsection{From ordinary to multilinear representations}

For ordinary representations, polynomial equations in a fixed number of entries provide strong restrictions on characteristics. The classical finite and cofinite alternatives, constructions realizing them, and the decision procedure for representation over some field are discussed in \cite[Chapter~6]{Oxl} and \cite[Section~5]{KPY}. Cartwright and Varghese \cite{CV} study the simultaneous prescription of linear, algebraic and Frobenius flock characteristic sets, including the possible pairs of linear and algebraic sets when the latter is finite or cofinite. Here both spectra concern sums of vector spaces, with exact or asymptotically vanishing relative errors.

The polynomial method for ordinary representation applies at every fixed width. If width can vary, however, the union of the resulting finite sets can carry information absent at each individual width.

K\"uhne, Pendavingh and Yashfe \cite{KPY} used the Weyl algebra to give a multilinear characteristic set consisting of all primes and excluding zero. They also proved that zero forces cofiniteness, and asked about an infinite set with infinite complement. Their von Staudt constructions and the earlier work of Evans and Hrushovski \cite{EH} are particularly relevant here. Incidences can express addition and multiplication. In matrix algebras the condition that a triple be independent is subtler than the nonvanishing of a scalar. A matrix difference of positive rank may have a large kernel. We require all determinants associated with undeclared triples to be units after specialization, in each characteristic under consideration.

The use of arrangements in the multilinear setting has connections with multilinear secret sharing \cite{Beimel}. K\"uhne and Yashfe proved undecidability of representability by $c$-arrangements with $c$ allowed to vary \cite{KYc}. Thus undecidability of multilinear representability for varying input matroids already has a separate proof. Our question holds a single finite matroid fixed and varies the prime. An effective construction for arbitrary enumerators yields both this fixed-object assertion and restricted decision problems on promised inputs.

\subsection{Approximation and finite entropy}

The polymatroidal rank associated with random variables goes back to work including Fujishige \cite{Fuj}. Relevant representations by codes and partitions are developed by Simonis and Ashikhmin \cite{SA} and Mat\'u\v{s} \cite{Mat}. The connection to ideal secret sharing is studied by Brickell and Davenport \cite{BD}. Finite groups enter the representability problem through Dowling geometries \cite{Dow}. In particular, Mat\'u\v{s} and Ben-Efraim \cite{MBE} study their representations by partitions.

K\"uhne and Yashfe \cite{KY} proved undecidability of entropic and almost multilinear representability. Their arguments include a passage from incidences to group actions and the use of generic choices in constructing representations. In their terminology almost multilinearity concerns arbitrarily small normalized errors. We track the characteristic and, for our examples, the absolute error at individual widths. For entropic representations we track which primes can divide the alphabet size, even when the original variables have no specified algebraic structure. The construction recovers only those relations needed on endomorphisms. It places no additivity requirement on every symbol of the original alphabet.

Network coding and index coding provide related settings where the alphabet is significant. El Rouayheb, Sprintson and Georghiades \cite{ESG} relate matroid representations to index coding, and Li \cite{Li} proved undecidability results about network coding and information constraints. We work directly with matroid ranks and do not require a reduction from any coding problem.

\subsection{Computations inside rank constraints}

Two companion manuscripts share parts of the algebraic method.
\emph{Finite attainment and prime spectra in index coding} uses the shift and centralizer construction of Section~\ref{sec:zero} to bound the extra broadcast length. \emph{Universality and strict positivity in linear rank cones} uses powers of a unit to track branching computations. Here the additional requirement is to control every subset rank of one finite matroid. We give the proofs independently of those manuscripts.

The algorithmic input below uses only elementary counter operations. Dudenhefner \cite{Dud} discusses universality and the dependence on the instruction set. For clarity we give the simulation needed here. The important features for our purposes are that a counter after $j$ steps cannot exceed $j$ and that checking a fixed finite prefix needs only finitely many scalar tests. The rank estimates later use the latter fact to produce a certificate independent of the size of the matrices. We never search for a stability theorem asserting that approximate matrix solutions can be converted into exact ones.

\section{Fields, widths and rank losses}\label{sec:fields}

\subsection{Varying fields at fixed width}

A rank table at width $d$ specifies the integers $\dim\sum_{i\in B}W_i$ for all $B$. It need not be a multiple of a matroid rank function. We first record what can be achieved by specialization. This also proves the necessity in Theorem~\ref{th:class}.

\begin{lemma}\label{lem:finite}
Any rank table over a field of characteristic $p>0$ occurs at the same width over a finite extension of $\FF_p$. A rank table in characteristic zero occurs over a number field and in all but finitely many prime characteristics.
\end{lemma}

\begin{proof}
Replace the ambient space by the sum of all the subspaces. Use a matrix of basis rows for each subspace. For every stack of whole matrices the assertion that its rank is $k$ says that all minors of size $k+1$ vanish and one minor of size $k$ is nonzero. For $k=0$ the latter is automatic. Fix a choice of witnessing minors from the given realization, and adjoin inverse variables for them.

The algebra generated by the entries and inverses over the prime field is nonzero and finitely generated. Its quotient by any maximal ideal is a finite algebraic extension of the prime field by the weak Nullstellensatz \cite{Stacks}. Reducing the equations there preserves each of the selected ranks in both directions. For the number field case, multiply each coordinate, including the inverses, by a common positive integer $N$ to make all the products algebraic integers. Thus the coordinates themselves lie in the ring of integers with $N$ inverted. Reducing at a prime ideal over $p\nmid N$ gives the assertion. Such an ideal exists by taking a maximal ideal containing the proper ideal generated by $p$. The latter is proper since $1/p$ is not an algebraic integer.
\end{proof}

In fact, if a given table does not occur over characteristic zero, only finitely many positive characteristics work at that fixed width. For each choice of witnessing minors the equations generate the unit ideal over $\QQ$, by the same maximal ideal argument. Clearing denominators gives a nonzero integer in the ideal generated over $\ZZ$. Its prime divisors are the only candidates for that choice, and there are finitely many choices.

\begin{lemma}\label{lem:field}
For a fixed characteristic the infimum of normalized defect is independent of the field. The existence of an exact representation with unspecified width is likewise independent of the field.
\end{lemma}

\begin{proof}
Over an extension $L/K$ of degree $l$, restriction of scalars multiplies every dimension, including the width, by $l$. Sums of the subspaces are unchanged as sets. Conversely extension of scalars preserves ranks by the minor criterion. Apply Lemma~\ref{lem:finite}, restrict to the prime field and then extend to the desired field. This preserves the ratio of defect to width. The argument works on each individual table, in particular on one with zero defect.
\end{proof}

To enumerate the positive characteristics of an arbitrary input matroid, search in parallel over finite fields and widths for the specified rank table. Finite fields can be constructed by irreducible polynomials or by searching finite operation tables and checking the axioms. The search is complete by Lemma~\ref{lem:finite}. The same lemma proves the required cofinite alternative if zero occurs. It also shows that existence of an exact representation in any characteristic implies existence in some positive characteristic.

\subsection{Approximation conventions}

Some definitions of almost multilinearity \cite{KY} allow dimensions of the individual points to vary within the tolerance. In a configuration with all ranks accurate to $e$, each dimension already differs from its target by at most $e$. Shorten by deleting basis elements, or enlarge after embedding in a bigger ambient space. The change on any sum caused by one such operation is at most $e$. Thus the convention changes the defect by at most a factor $1+|E(M)|$. The infimum-zero property is identical. The quantitative statements here use the exact singleton convention.

If $W^{(j)}$ have widths $d_j$ over the same field, their pointwise external direct sum has width $\sum_j d_j$ and defect at most the sum of their defects. In particular, if some sequence of widths has normalized defects tending to zero, the optimal normalized defects over all widths tend to zero. For fixed $\varepsilon>0$ choose one width $h$ with normalized defect below $\varepsilon$. Repeat this block $\lfloor d/h\rfloor$ times and fill the remainder with any subspaces of the prescribed singleton dimensions, costing at most $|E(M)|h$ in absolute defect. Letting $d$ tend to infinity proves the assertion. A quantitative version will be used in Section~\ref{sec:descent}.

\subsection{Forms and matrices}

Matrices act on columns. A subspace of dimension $d$ is the row space of a matrix with $d$ rows of full row rank. The rows define a surjective linear form with values in $K^d$ on a common source. A joint map is a vertical stack, and its rank is the dimension of the sum of row spaces. Multiplying on the left by an invertible matrix merely changes the labels of the output. A common change of source coordinates preserves all joint ranks.

For rank three at exact width $d$ a basis triple identifies the effective source with $(K^d)^3$. Every pair of distinct points in a simple representation maps onto $(K^d)^2$. For three collinear points one output is a linear function of the other two. Indeed the joint rank of those two equals the rank of all three, giving the required kernel inclusion. Expressed as a sum of two matrix multiples of the pair, the two coefficients of the function are invertible by surjectivity of the other pairs. We will need a quantitative version of these observations.

Let $\cE$ be a finite system of noncommutative polynomial equations in matrix variables with integer coefficients and a distinguished unit. In dimension $d$ interpret its unit by $I_d$. Denote by $\Def_{\cE}(X)$ the maximum of the ranks of the differences between the two sides of its equations. Each equation counts separately. For instance, if two errors of rank one occur in different equations, the maximum is one even when the errors have disjoint images.

\begin{lemma}[Elementary costs]\label{lem:rank}
The following rules hold over every field.
\begin{enumerate}
\item Restricting a source by codimension $h$ costs at most $h$ in every joint rank. Altering one output map by a matrix of rank $h$ has the same cost.
\item The rank of a sum or of a vertical or horizontal concatenation is bounded by the sum of the constituent ranks. Multiplication on either side cannot increase rank.
\item If $X,Y$ are square matrices of the same size, then
\[
         \rk(I-XY)=\rk(I-YX).
\]
A square matrix with nullity at most $h$ can be made invertible by a change of rank at most $h$.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first assertion the contribution lost comes from a complement, or from the image of the change. The second follows by factoring through the direct sum of the individual images. For the third, $Y$ is an isomorphism from the fixed space of $XY$ onto the fixed space of $YX$ with inverse $X$. To repair a square map, send its kernel isomorphically to a complement of its image and keep its action on a complement of the kernel.
\end{proof}

Consequently, a finite calculation by substitution of equalities admits automatic rank bounds. For products this follows from
\[
             AB-A'B'=(A-A')B+A'(B-B').
\]
A repeated occurrence counts repeatedly. This treatment does not involve any bound on the entries, any norm on the field, or any simultaneous choice of large invariant subspaces.

\section{An incidence construction for matrix equations}\label{sec:geom}

\begin{theorem}[Incidence transfer]\label{th:transfer}
From $\cE$ one can construct a simple rank-three matroid $M(\cE)$ and positive integers $C,D$ with the following properties.
\begin{enumerate}
\item Matrices of size $d$ with defect $e$ over $K$ give subspaces of width $d$ and defect at most $e$ over $K$ provided $K$ is infinite or $|K|>Dd$. Every basis has rank $3d$.
\item Conversely, subspaces of width $d$ with defect $e$ over any field $K$ give matrices of size $d$ over $K$ with defect at most $Ce$.
\item An entropic representation has scale $\log q$ for an integer $q>1$. Each prime $p\mid q$ gives an exact matrix solution over $\FF_p$ of dimension $v_p(q)$.
\end{enumerate}
Here $v_p(q)$ is the exponent of $p$ in $q$. The third assertion is proved separately in Section~\ref{sec:entropy}.
\end{theorem}

The threshold $Dd$ concerns the field size, even when all input matrices have entries in a much smaller field. The converse uses linear operations on the given data and a bound on the losses, with no condition on the field size.

\subsection{Separating the two factors}

Start with a finite list of integer polynomial equations on noncommuting variables and the identity. By introducing variables for intermediate operations, use only signed sums of variables, the identity and ordered products of two variables, set equal to zero. Negatives are signs on terms. Include a dummy variable if needed.

For each variable make two lists of \emph{four} new symbols, one left list and one right list. Require equality of the two sums by a signed equation. In the old equations replace each variable by its left sum, using the right sum instead at every right factor of a product, then distribute. Introduce a product label for each ordered pair of a left symbol $L$ and a right symbol $R$, with intended value $LR$. Use all pairs, whether needed or not. Products now count as individual terms in the signed equations. Add the tautology $1-1=0$ so at least one equation is present.

\subsection{Cyclic lists}

For each signed equation choose an odd $m\ge7$ and use a cycle of $2m$ edges indexed from zero. Even positions have positive sign and odd positions negative. Place the terms in the first half, matching their signs, at positions separated by at least three in cyclic distance modulo $m$. We always leave the first and last positions of the first half vacant. The explicit spacing rule below makes this possible by choosing $m$ large. At their opposite positions put zero. At every remaining opposite pair put a fresh common padding label used only on this pair. The two signs cancel. Consecutive edges have different labels even across the ends of the list.

In a cyclic interval of length at most $m$ no padding pair occurs twice. An interval of length at least two contains at least one padding label, and one of length at least three contains at least two. These statements follow by reduction of positions modulo $m$. They apply also to the shorter of the arcs joining two distinct vertices.

\subsection{Points and lines}

The points are named for their intended linear forms in independent coordinates $u,v,w$. Names are formal at this stage. Write $\mathcal D$ for the identity, all left and right symbols, all product labels and all padding labels. Let $\mathcal F$ omit the right symbols from $\mathcal D$ and $\mathcal G$ omit the left symbols. The zero label is separate.

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule Point & Linear form\\
\midrule
$U,V,W$ & $u,v,w$\\
$F_a$, $a\in\mathcal F$ & $a^{-1}u+w$\\
$G_b$, $b\in\mathcal G$ & $bv+w$\\
$H_c$, $c\in\mathcal D$ & $u-cv$\\
Left vertex & $w+tv$\\
Right vertex & $u+w+tv$\\
\bottomrule
\end{tabular}
\end{center}

Here $t$ is the height of that vertex. Use $H_0=U$. Each cycle starts at a left vertex and alternates sides, traversing edge zero first. Its vertices are all new points.

Declare the following lines, making every remaining pair a two-point line.

\begin{itemize}
\item The line at infinity contains $U,V$ and all $H_c$.
\item The horizontal axis contains $U,W$ and all $F_a$.
\item The left vertical line contains $V,W$, all $G_b$ and all left vertices.
\item The right vertical line contains $V,F_1$ and all right vertices.
\item Declare the triples $F_a,G_b,H_c$ for $a=1,c=b$ or $b=1,c=a$ whenever the indicated points exist. Also declare $F_L,G_R,H_{LR}$ for every left and right pair.
\item For each cycle edge with label $c$, declare the triple of its endpoints and $H_c$.
\end{itemize}

Two distinct listed lines meet in at most one point. For the product triples this uses the distinct ordered labels, with neither a left nor a right symbol itself a product. For the cycles it uses the distinct adjacent labels. Thus this defines a simple rank-three matroid independently of the solvability of the equations. Explicitly, take all noncollinear triples as bases. For basis exchange the two retained points determine a unique line and the other basis has a point off it. The axes $U,V,W$ form one basis.

\subsection{Explicit sizes and local consistency}

A signed list of length $k$, counted with multiplicities, can use $m=6k+7$. For term $j=0,\ldots,k-1$ choose position $6j+2$ if positive and $6j+3$ if negative. The choices have gaps at least five, including across the end modulo $m$ when there are at least two. Positions $0,m-1$ are vacant. Thus the closing edge $2m-1$ carries a padding label. At a paired position carrying zero the other member carries a genuine term. The formal zero is never used as a genuine term. This gives the stated spacing even for repeated terms and in characteristic two.

If there are $n$ variables after introducing intermediate values and $l$ padding labels in total, then
\[
    |\mathcal D|=1+8n+16n^2+l,\qquad
    |\mathcal F|=|\mathcal G|=|\mathcal D|-4n.
\]
Counting the distinct names gives
\[
     |E(M)|=3+3|\mathcal D|-8n+\sum_{\text{lists}}2m.
\]
All these quantities are computable before seeking a solution. Integer coefficients may be implemented by repeated addition or a binary chain of doubling and adding. The latter keeps the construction polynomial in the size of an input arithmetic circuit when using the entire pair list. A product and a sum both have fan-in two, signs are allowed and an integer constant is charged its bit size. After expansion each gate equation has bounded length up to the fixed number of shares. There are linearly many gates and lists, quadratically many product labels, and a polynomial number of triples to inspect. For a full rank table, its exponential output size is additional.

To check uniqueness of a line through each pair, among the first four large lines the nonempty intersections are the designated axis points, including $F_1$. A declared product triple contains at most one point on each of these lines. For an $F,G$ pair its product label is unique. For a fixed $F$ and $H$, the identity cases and the ordered-product case give at most one $G$, since the product labels are new and record both ordered factors. The same check works with $F$ and $G$ interchanged. Repeated descriptions of the identity triple are counted once. On a cycle, a vertex appears in only two edge triples and these have distinct directions. A direction, including $U$, never coincides with a vertex. The edges have one endpoint on each vertical and the third point at infinity distinct from $V$. These checks show in particular that the closing triples really have only three points on their lines.

\section{Preserving all bases}\label{sec:generic}

\subsection{Exact equations and rational functions}

Suppose the equations have a solution of size $d$ over an infinite field. For each list of four symbols choose the first three to be independent scalar parameters times the identity, and take the last to be the prescribed matrix minus their sum. Use independent scalar parameters also for all padding labels. Evaluate ordered products in order. For each cycle start with a fresh scalar parameter times the identity as height and propagate by
\[
 t_{\rm right}=t_{\rm left}-c.
\]
The signed equation is precisely the closing condition. The intended forms above therefore satisfy the required incidences, since $a(F_a-G_b)=u-abv$ and the right form minus the left form is $u-cv$.

We next show that all unintended triples are bases on one common nonempty open set. It suffices to prove each required determinant is a nonzero rational function. All parameters are central. The following details are important in finite characteristic.

\subsection{Before adding the cycle vertices}

Fix one determinant test at a time. Any three or fewer symbols from one list are independent scalar variables up to fixed matrix translations, by an invertible linear change of scalar parameters. Indeed if the fourth share is used, at least one of the first three is absent. Replace the parameter of an absent share by the negative sum of all three parameters. This change has determinant $\pm1$ and makes the fourth share equal to the prescribed matrix plus the new scalar multiple of the identity. The other used parameters are unchanged. The changes for different lists are independent. We may choose different changes for different determinant tests, since each proves nonvanishing in the same original polynomial ring. Consequently all nonzero labels are invertible generically, as are the differences of distinct labels including zero. Indeed after this change each label has highest homogeneous part a scalar monomial times the identity. For each pair comparison these monomials are distinct, counting a left and right symbol as different variables even when they belong to the same original unknown. A nonzero highest scalar part gives a nonzero determinant by taking its $d$th power.

For $a\in\mathcal F$, $b\in\mathcal G$, $c\in\mathcal D\cup\{0\}$ the difference $ab-c$ is likewise generically invertible unless the corresponding product was declared. Each list contributes at most three distinct symbols here. Equality of the formal monomials can only come from the identity cases or a left symbol followed by a right symbol. In particular the reverse product of these two symbols never appears as another candidate on the same pair of axes. To see this exhaustively, give weight one to every raw share and padding symbol, two to an ordered-product label and zero to the unit. If $a,b$ are both nonunits and their scalar monomial equals that of $c$, both weights must be one. The only eligible $c$ is then an ordered-product label. Its factors must be the indicated left and right shares since the first axis omits raw right shares and the second omits raw left shares. If one factor is the unit, equality of the monomials requires the other label to equal $c$. This explains the separation of left and right lists. Here a nonunit means a label other than the formal unit, irrespective of invertibility after specialization.

For clarity, two points on any one of the three original lines span its coordinate plane by these invertibilities. Each point off that line has invertible coefficient on the coordinate missing from that plane. The only other triples to check are $F_a,G_b,H_c$, for which elimination uses $ab-c$ up to multiplication by units. This verifies every triple among the original points. In particular there is no assumption that the given solution has invertible variables.

\subsection{Including all cycle vertices}

Regard affine points as $Xu+Yv+w$. Their horizontal coordinates $X$ are zero, $I$, or one of the $a^{-1}$. Distinct horizontal coordinates have invertible differences. Heights on a single vertical line have invertible differences between distinct points. For a vertex versus an original point or a point from a different cycle this follows from the independent starting height. For two vertices of the same cycle on the same side, the intervening shorter arc has even length at least two. Its sum contains a free padding variable with coefficient $1$ or $-1$.

Two distinct directions at infinity together with any affine point form a basis. For one direction and two affine points the vertical direction $V$ just tests the horizontal coordinates. For $H_c$, elimination tests
\[
Y_2-Y_1+(X_2-X_1)c.
\]
If only one of the two points is from a given cycle, its starting height makes the determinant nonzero. For opposite sides of the same cycle, neighboring vertices give exactly their declared label by the label difference test. For nonneighbors the shorter arc has odd length at least three, so at least one of its two or more free padding symbols remains even after comparison with $c$. Equal horizontal coordinates were treated above.

For three affine points, two with equal horizontal coordinate settle the question by the height difference test. With all three horizontal coordinates distinct and a cycle vertex present, either one cycle contributes a single point, or two vertices come from the same cycle and the third point is original. In the first case subtract the other two forms to recover a relation with invertible horizontal coefficient. Eliminate $u$ and use the single free starting height as the leading scalar coefficient on $v$. In the second case subtract the two cycle forms first, obtaining an invertible horizontal coefficient and cancelling the common starting height. Comparing either vertex with the third point now leaves that height free after eliminating $u$. This proves all required invertibilities.

\subsection{The closing edge with nonzero residual}

We now remove the hypothesis of an exact solution. Evaluate every intermediate sum, product and constant exactly on the given matrices. Compare only the two final expressions in each original equation. Thus the resulting system of signed lists has a residual $D_j$ of rank at most $e$ on each list $j$. The share sums coincide exactly on the left and right, each product label multiplies the intended shares in order, and the sum on each comparison is precisely the original residual. In particular $D_j$ is independent of all the new parameters, even those used in the share lists.

Propagate heights from the chosen left vertex up to the final right vertex using the first $2m-1$ edges. Let $c_i$ denote the label value on edge $i$. In the order of traversal the height increments are $(-1)^{i+1}c_i$, and consequently
\[
      t_{2m-1}-t_0+c_{2m-1}
           =-\sum_{i=0}^{2m-1}(-1)^i c_i=-D_j .
\]
The last incidence can fail. The stack of its two vertices and its direction has rank exactly $2d+\rk D_j$. In fact the left form has coefficient $I$ on $w$, and the direction has coefficient $I$ on $u$. Subtracting these two forms from the right form leaves only $-D_jv$.

Three checks make the earlier generic argument applicable.
\begin{enumerate}
\item Passing from a height difference to a shorter arc crossing the closing edge adds or subtracts the fixed matrix $D_j$. An uncancelled padding symbol still contributes a scalar variable with coefficient $\pm I$.
\item A comparison on the closing edge itself with any direction $H_c$ other than its designated one involves
\[
                  c-c_{2m-1}-D_j .
\]
The last label is padding. Its independent scalar variable occurs in neither $c$ nor $D_j$, so this matrix is generically invertible. This also covers $c=0$. Comparison with $V$ uses only the two horizontal coordinates.
\item Every comparison using a free initial height has the same coefficient of that height as before. For example when two vertices of one cycle occur with an original point at a third horizontal coordinate, solve for $u$ by subtracting the two vertex forms. This eliminates the initial height. Subtract one vertex form from the original point and substitute this solution for $u$. The coefficient of the initial height in the remaining matrix on $v$ is still $\pm I$.
\end{enumerate}

These checks also address characteristic two. Neither cancellation between opposite padding labels nor survival of a single padding label calls for division by two.

Each pair extends to a basis in the specified simple matroid, so every pair is exactly independent. The four long lines have all their forms in the corresponding spans of two outputs. For the right line this span is that of $V$ and $F_1$. Every other line with at least three points has exactly three points. The triangles and all nonclosing edges have the required dependence. A set of rank three contains a basis and the common source has dimension $3d$. Thus the only possible deviations occur on the individual closing triples. Errors from different cycles do not accumulate in the maximum over subsets.

\subsection{A degree bound linear in width}

A naive clearing of the denominators of $a^{-1}$ in every entry of a determinant can give a needlessly large degree. Independently relabel the output of every $F_a$ by multiplying by $a$. Its form is now $u+aw$. All entries in all forms are polynomials of total degree at most two in the scalar parameters. This includes the heights, which are sums of terms of degree at most two. Let $\mathcal B$ be the set of basis triples. Form a polynomial $P$ by multiplying
\begin{itemize}
\item the determinants of $a$ for $a\in\mathcal F$, and
\item the determinants of all the relabeled basis triples, in any fixed row order.
\end{itemize}
The rational-function argument proves every factor is nonzero as a polynomial over the field in question. The polynomial ring has no zero divisors. We have
\[
 \deg P\le (2|\mathcal F|+6|\mathcal B|)d=:Dd .
\]
The bound is uniform in the input matrices. An infinite field admits a specialization avoiding the zero set. So does a field of size greater than $Dd$. Indeed a polynomial of degree less than the field size in each separate variable vanishing on the whole grid would be zero. This follows by induction using the one-variable root bound on the last variable, then applying the induction to each coefficient. This is the elementary grid form of polynomial identity testing, cf.\ \cite{Schwartz}. At a specialization with $P\ne0$ we can undo all relabelings, and the rank assertions follow. This proves part~1 of Theorem~\ref{th:transfer}.

\section{Reading the equations with rank bounds}\label{sec:recover}

We prove part~2 of Theorem~\ref{th:transfer}. Starting with defect $e$, we work in the original characteristic and express every cost as a multiple of $e$. The constants below allow one to compute a gap from a rejection without any optimization. The approximate relations need never hold exactly on a common invariant subspace.

\subsection{Choosing three coordinates}

Quotient the common source by the common kernel of all forms. Its dimension is now the rank of the entire set, hence at most $3d+e$. The joint map of $U,V,W$ has rank at least $3d-e$, so its kernel has dimension at most $2e$. Restrict to a complement of that kernel. The resulting source identifies with a subspace of $(K^d)^3$ of codimension at most $e$. Extend every form to this full space, extending $U,V,W$ as the coordinate projections. Restriction and extension cost at most $3e$ in each joint rank. Hence we may use coordinates $u,v,w$ with each rank accurate to $4e$.

Let $x,y,z$ be an invertible linear change of the three coordinates, with $x,y$ actual outputs at two points of the configuration. Suppose another point declared on their line has form
\[
                          A x+B y+C'z
\]
and the three joint ranks involving it and one or both endpoints are accurate to $h$. Its triple with $x,y$ has rank $2d+\rk C'$, giving $\rk C'\le h$. Delete $C'z$. The two pair tests now imply $\rk A,\rk B\ge d-2h$. Repair $A,B$ to units by Lemma~\ref{lem:rank}. In total we changed the one output by rank at most $5h$. This argument is valid even when $2h\ge d$.

Apply this rule independently to the $F,G,H$ points with the relevant two original axes and $h=4e$. The endpoints remain fixed. Invertible output changes now make the coefficient of $w$ the identity at every $F,G$, and the coefficient of $u$ the identity at every $H$. Change the input coordinates $u,v$ by the two invertible matrices appearing at $F_1,G_1$, relabeling the corresponding axes and renormalizing the $H$ outputs. This gives
\[
      F_1=u+w,\qquad G_1=v+w .
\]
All remaining coefficients on the indicated two axes stay invertible.

For a left vertex use the same repair with $V,W$. For a right vertex take coordinates $v,u+w,u$, which form a basis since the second and third recover $w$. The two endpoints are $V,F_1$. Their joint ranks with the unchanged right vertex are accurate to $4e+20e=24e$ because $F_1$ underwent one repair. The right vertex therefore costs at most $120e$. Relabel vertex outputs so that the coefficient of $w$ or $u+w$ is the identity. No later step repairs an endpoint a second time.

Every triple of the new forms is accurate to
\[
                       H=(4+3\cdot120)e=364e.
\]
Changes of input coordinates and invertible output relabelings cost nothing. At $e=0$ all changes were mere choices of coordinates.

\subsection{Directions and products}

Write the resulting forms with separate unknowns on their three lines.
\[
 F_a=A_a^{-1}u+w,\qquad
 G_b=B_b v+w,\qquad H_c=u-C_c v.
\]
Here $A_1=B_1=I$, and $C_0=0$. The rank of a triangle with one such point on each line is
\[
                 2d+\rk(A_aB_b-C_c).
\]
Indeed the first two equations can be solved with $v$ free since $A_a$ is a unit, and
\[
                A_a(F_a-G_b)-H_c=(C_c-A_a B_b)v .
\]
It follows that $\rk(A_a-C_a)\le H$ using $b=1$ and $\rk(B_b-C_b)\le H$ using $a=1$. In particular $\rk(I-C_1)\le H$. On product labels the triangle gives
\[
                     \rk(C_{LR}-C_L C_R)\le3H .
\]
There is no implicit commutation here. Left multiplication by $A_a$ fixes the order.

On an edge the endpoint forms have difference $u+(t_{\rm right}-t_{\rm left})v$. Computing its triple rank by elimination as in Section~\ref{sec:generic} gives
\[
                 \rk(t_{\rm right}-t_{\rm left}+C_c)\le H .
\]
Adding these equations with alternating signs around a cycle of length $2m$ cancels every height. The padding cancels identically since each of its occurrences uses the same direction. Thus evaluating the signed terms as the corresponding $C$ matrices gives rank residual at most $2mH$. Replace $C_1$ by $I$ and each $C_{LR}$ by $C_L C_R$. A list of $k$ genuine terms then costs at most
\begin{equation}\label{eq:cost}
                            (2m+3k)H .
\end{equation}
This estimate counts terms with repetitions.

\subsection{Eliminating intermediate variables}

For an original or intermediate variable $X$, let $X^\ell,X^r$ be the sums of its four respective $C$ matrices. Denote by $h_X$ the bound \eqref{eq:cost} on its equality list. Then
\[
                   \rk(X^\ell-X^r)\le h_X .
\]
Use $X^\ell$ as the value of $X$. After distributivity, replacing a right sum $X^r$ in a product by $X^\ell$ costs at most $h_X$. Thus each gate equation has an explicit cost, namely \eqref{eq:cost} plus the costs of the right occurrences. Scalar constants are the identity with a sign or are computed by gates.

These approximate gate values might not be the actual evaluations on the chosen original variables. Process gates in their evaluation order. Give each original variable and the identity discrepancy zero. If a gate outputs $Y$ with its own bound $h$ and inputs of discrepancies $h_1,h_2$, assign discrepancy $h+h_1+h_2$ to $Y$. The telescoping rule bounds the rank of the difference between the assigned $Y^\ell$ and the actual evaluation by that discrepancy. Add the two final discrepancies to the bound of each final comparison. The maximum of all resulting coefficients of $e$, increased to at least one, is the claimed $C$.

For example, consider the equation $X^2=X$ expressed without an intermediate product gate. Its signed comparison uses $16$ product labels and four left labels. The rank residual before substituting the right sum is at most $(2m+60)H$. As a sum of products it is $X^\ell X^r-X^\ell$. One substitution after collecting terms costs only $h_X$. This illustrates why both equation lists are needed. Recovering invertible individual summands poses no obstruction to recovering a singular idempotent as their sum.

We have proved part~2 of Theorem~\ref{th:transfer}. In particular the transfer gives an exact converse in the original width, without any genericity assumption on the given representation.

\section{A characteristic-dependent computation}\label{sec:machine}

We construct the equations to be used in Theorem~\ref{th:joint}. In this part of the argument $S$ and $T$ denote the prime sets of that theorem. The finite control and the number of equations may depend on the two programs. They do not depend on the field in which a representation is sought.

\subsection{Reading the characteristic}

On input $p$, run the enumerations of $S$ and of $\PP\setminus T$ in alternating steps. Accept upon seeing $p$ in the first, reject upon seeing it in the second. The sets are disjoint. Thus there are three possibilities, acceptance, rejection and an infinite computation.

Use a deterministic counter program with natural-valued counters and finitely many states. We may arrange that each step is an increment, a decrement guarded by positivity, a test for zero or a change of finite state. In particular no counter changes by more than one. To recall why these instructions suffice, a stack with symbols $1,\ldots,b-1$ is coded as a base-$b$ integer with the top symbol least significant. The empty stack is zero. Pushing $a$ replaces $x$ by $bx+a$. Transfer the $x$ units to a scratch counter, adding $b$ units per unit, then add $a$ and transfer back. Popping transfers one unit for each complete group of $b$, tracking the remainder in the finite control. Empty stacks can be tested separately. Two such stacks and a scanned symbol simulate the parts of a tape to either side of its head, with empty reads interpreted as blanks. Input $p$ can be supplied in unary by an initial loop. These are elementary instances of counter machine simulation \cite{Dud}.

To obtain the input from the field, use a special initial phase. The following description gives scalar configurations. We then express the instructions by matrix equations and prove that matrix solutions must follow the stated computation even when the matrices are not diagonalizable.

Let $u\ne0$ be a parameter kept unchanged. It is useful to treat the clock $c$, additive register $a$ and registers $z_i$ separately. The clock starts at one and is multiplied by $u$ on every step. Each $z_i$ starts at one and represents a value $h_i$ by $u^{h_i}$. The register $a$ starts at zero. Require $c\ne1$ at every state other than the start, including both terminal states. There are no transitions back to the start.

The first step and each step in the counting loop make the updates
\[
        a\longmapsto a+1,\qquad z_1\longmapsto uz_1 ,
\]
and leave that loop if the updated $a$ is zero. The guard thus tests the old polynomial $a+1$. Use distinct states for the initial instruction and its repetition. In characteristic $p>0$ the first zero after a positive number of steps occurs exactly at $p$. The first counter then holds $p$, and the remaining counters hold zero. In characteristic zero this loop never terminates.

Subsequent increments and decrements of counter $i$ multiply $z_i$ by $u$ and $u^{-1}$ respectively. The guard for zero tests $z_i-1$. We will verify the use of this guard before invoking it in the induction. In the intended computation every $h_i(j)$ at time $j$ satisfies
\begin{equation}\label{eq:step-bound}
                         0\le h_i(j)\le j
\end{equation}
by the unit update rule, including during initialization. All unchanged coordinates are copied. In the remainder of the construction count time from the original start at zero and include the counting loop in the time.

\subsection{Corners}

All equations are written in a single matrix size. A variable $E$ satisfies $E^2=E$. The active space is its image. Every active variable $X$ satisfies $X=EXE$. In all active equations the multiplicative identity is $E$. Thus an exact solution splits into the active system on $\im E$ and zeros on $\ker E$. The equations themselves are polynomial, so they can still be tested on an assignment in which $E$ is not quite idempotent.

An injection of the image of an idempotent $J$ into $k$ copies of the image of an idempotent $P$ can be imposed with fresh variables by
\begin{equation}\label{eq:ineq}
                       \sum_{i=1}^k B_i P D_i=J.
\end{equation}
The inequality $\rk J\le k\rk P$ is necessary. Conversely choose any injection of $\im J$ into $(\im P)^k$ and take its components after projection by $J$ for the $D_i$. Extend a left inverse to the whole target and use its components for $B_i$. If the equation is active and both idempotents are in the corner, take all these maps within the active space. This use of \eqref{eq:ineq} imposes no condition of intertwining with any of the other variables.

\subsection{States and guards}

The coordinate variables are $U,C,A,Z_i$. They all commute with one another, and $U,C,Z_i$ are required to be units in the active corner, with both inverse identities imposed. The symbols $U,V,W$ of the earlier matroid construction play no role in these equations. An inverse can be introduced as a separate variable. It suffices to impose commutation also with the inverses where needed, and doing so does not restrict the exact solutions.

For each state $s$ list its possible branches, including the two outcomes of any test. A terminal state has one branch. For each branch $b$ introduce an idempotent $P_b$. Impose both ordered zero products on distinct branches, commutation with the coordinates, and
\[
                 \sum_b P_b=E,\qquad P_s=\sum_{b\text{ at }s}P_b .
\]
Here $P_s$ abbreviates the sum rather than an additional unknown. Use distinguishable names for states and branches. Put $P=P_{\rm start}$ and impose
\[
                  CP=P,\qquad Z_iP=P,\qquad AP=0.
\]
Require $P_{\rm reject}=0$. There is no analogous vanishing requirement on acceptance.

On branch $b$ a zero guard for a polynomial $g$ is the equation $gP_b=0$. For a nonzero guard require a two-sided inverse in the $P_b$ corner, by introducing $B=P_b B P_b$ with
\[
              B(P_b g P_b)=P_b=(P_b g P_b)B .
\]
In particular impose this for $C-E$ at each branch of every nonstart state. These equations allow zero-dimensional branches. A branch with no conditional instruction needs no guard apart from the nonreturn test, when applicable.

\subsection{Transitions and total dimensions}

For each nonterminal branch $b$ with target state $s'$ introduce $L_{bi},R_{bi}$ for $i=1,2$ and impose
\begin{align}
 L_{bi}&=P_{s'}L_{bi}P_b,\qquad R_{bi}=P_b R_{bi}P_{s'},\\
 R_{b1}L_{b1}+R_{b2}L_{b2}&=P_b,\label{eq:joint-injection}\\
 YL_{bi}&=L_{bi}f_{b,Y}\quad(Y=U,C,A,Z_1,\ldots,Z_k).\label{eq:intertwine}
\end{align}
Here $k$ counts the natural counters. The expressions $f_{b,Y}$ are the updated coordinates just specified. In particular
\[
 f_{b,U}=U,\quad f_{b,C}=UC,\quad
 f_{b,Z_i}\in\{Z_i,UZ_i,U^{-1}Z_i\}.
\]
For $A$ the two possible updates are $A+E,A$. Equation~\eqref{eq:joint-injection} requires joint injectivity of the two components on the branch. Given such injectivity, a supported left inverse exists by extending from the image as in \eqref{eq:ineq}.

Finally impose \eqref{eq:ineq} twice, with distinct variables and with the triples $(J,P,k)$ there equal to
\[
                         (E,P,3),\qquad(I_d,E,2).
\]
Only the last equation is external, with its variables unrestricted in the ambient space. These choices allow an active space as small as half the ambient one, but never permit the start space to vanish in an exact positive-dimensional solution. We write $\cE_{S,T}$ for the resulting finite equations, with the enumerators understood. In formulas for exact solutions we can work on the active space and write its identity as $1$.

\section{Exact solutions and their sizes}\label{sec:exact}

\subsection{The compulsory trajectory}

\begin{lemma}\label{lem:halt}
An exact solution of $\cE_{S,T}$ in positive dimension is possible only in a characteristic $p\in S$. In any such solution, if acceptance occurs at time $t$, every eigenvalue of $U$ on the start space has multiplicative order greater than $t$, allowing infinite order.
\end{lemma}

\begin{proof}
Extend scalars to an algebraic closure. On each state use the simultaneous generalized eigenspaces of the coordinates. Since the coordinate matrices commute, one may first use the primary decomposition for one, then apply the next within each summand, and continue through the list. Each branch projection preserves the resulting joint spaces. A polynomial in the coordinates on one joint space is its scalar evaluation plus a nilpotent. Indeed the differences from the eigenvalues are finitely many commuting nilpotents. A long enough product of these contains a sufficiently high power of one of them. This proves that the ideal they generate in the commutative coordinate algebra on that space is nilpotent. Inverse variables for units also give the expected inverse eigenvalues, by the finite geometric series.

Consequently the joint space at a given state is wholly in the branch prescribed by the scalar tests, whenever it is nonzero. A zero test on a nonzero scalar evaluation would assert that a unit vanished on a nonzero summand. A nonzero test on a zero scalar evaluation would invert a nilpotent on a nonzero summand. The branch projections sum to the identity of the state, so the indicated alternatives exhaust the possibilities.

The start has positive dimension. On one of its joint summands let $u$ denote the eigenvalue of $U$. All other start scalars are prescribed. The images of that summand under both transition components lie in the joint space at the target with the updated scalars. For example, if the source tuple is $\lambda$, then
\[
 (Y-f_{b,Y}(\lambda)1)^N L_{bi}
          = L_{bi}(f_{b,Y}-f_{b,Y}(\lambda)1)^N
\]
kills the source summand for $N$ sufficiently large. Joint injectivity forces the dimension of the target joint space to be at least the ceiling of half the source dimension.

If $u$ has finite order $h$, all counter comparisons through time $h-1$ are faithful by \eqref{eq:step-bound}. The computation cannot reach time $h$ even at a terminal state, since a nonzero target would have clock eigenvalue one on a nonstart state. It must therefore terminate earlier. If $u$ has infinite order, the comparisons are always faithful and the clock has pairwise distinct eigenvalues along the trajectory. A finite-dimensional matrix has only finitely many eigenvalues, so again the computation must terminate. Rejection is impossible because its state projection vanishes. In characteristic zero the initialization never terminates, a contradiction. In positive characteristic termination is acceptance, exactly at a prime in $S$.
\end{proof}

\subsection{The least matrix size over the prime field}

It is useful to know how much size an exact solution can require. In the next calculation $t$ denotes acceptance time and $s_t$ the sum of sizes along a trajectory. These sizes apply to the matrix system, before any extension to avoid extra incidences. We give the cut-off because ruling out smaller exact solutions also bounds finite alphabets later.

\begin{proposition}\label{prop:threshold}
At an accepted prime $p$ put
\begin{align*}
    r&=\min\{e\ge1:p^e-1>t\},\\
    s_t(m)&=\sum_{j=0}^t\left\lceil m/2^j\right\rceil,\qquad
    m_*=\min\{m\ge1:s_t(m)\le3m\}.
\end{align*}
Exactly the dimensions at least $d_p=r\,s_t(m_*)$ admit exact solutions to $\cE_{S,T}$ over $\FF_p$.
\end{proposition}
\begin{proof}
The minimum defining $m_*$ exists since $s_t(m)\le2m+t$. Work over the algebraic closure for the lower bound. The start summands are indexed by distinct eigenvalues $u$ with multiplicities $m_u$ equal to the dimensions of the generalized eigenspaces there. The argument of Lemma~\ref{lem:halt} applies to all vectors of each such space. Different $u$ values remain distinct throughout. Time indices on a given trajectory remain distinct because of the clock. Thus the contributions of all the indicated summands add, even if the state names repeat. Writing $a$ for the active dimension gives
\[
                 \sum_u s_t(m_u)\le a\le3\sum_u m_u .
\]
At least one $u$ satisfies $s_t(m_u)\le3m_u$. For this $u$, all its Frobenius conjugates have the same multiplicity. To see this, the entrywise $p$th-power bijection preserves the matrices and identifies the generalized eigenspaces semilinearly. If the Frobenius orbit has length $l$, then $u\in\FF_{p^l}$, so $p^l-1>t$ by the order restriction. Its orbit therefore contributes at least $r\,s_t(m_*)$ to $a$, by monotonicity of $s_t$.

For the other direction take a generator $u$ of $\FF_{p^r}^\times$, whose order exceeds $t$. Put a scalar block of dimension $\lceil m_*/2^j\rceil$ at time $j$, with coordinates exactly the specified trajectory. The branch projection includes that entire block if its instruction and guards agree. Send each nonfinal block injectively into two copies of the next, possible because
\[
                 \lceil m_*/2^j\rceil
                   \le2\lceil m_*/2^{j+1}\rceil .
\]
Within one branch, different source blocks use distinct target time blocks. Their maps can therefore be combined with a joint left inverse. Taking all time blocks gives active dimension $s_t(m_*)$ over the extension, with the required comparison to the start dimension. Restrict scalars in every matrix to obtain an active solution in dimension $d_p$ over the prime field.

Take $k$ copies of this active model and use the remaining space as the zero corner. The external comparison permits every integer dimension from $kd_p$ through $2kd_p$. Since $k+1\le2k$ for $k\ge1$, the intervals cover all integers from $d_p$ onward.
\end{proof}

Here scalar restriction of a matrix means writing the same additive map using a basis over the smaller field. The operation respects identity, sums and ordered products. For a polynomial system over $\ZZ$ all equations survive exactly. It also multiplies every residual rank by the extension degree, which is important for approximate solutions.

\section{The distinction between rejection and divergence}\label{sec:gap}

Lemma~\ref{lem:halt} treats nontermination and rejection alike. Their behavior for approximate solutions is quite different. We first construct small-error models, then give a finite rank calculation excluding them at a rejected prime.

\subsection{Truncating an infinite computation}

\begin{proposition}\label{prop:small}
In characteristic zero or in any characteristic in $T$, at every dimension $d$ there are matrices with defect at most one over every infinite field of the indicated characteristic. The construction also works in every finite field of that characteristic with more than $2d+1$ elements.
\end{proposition}

\begin{proof}
Consider first a computation which continues forever. For a time horizon $j$ use one block at each time $i=0,\ldots,j$, with dimensions
\[
                           2^j,2^{j-1},\ldots,2,1 .
\]
Use a nonzero scalar $u$ with $u^h\ne1$ for $1\le h\le j$. In an infinite field the union of the zero sets of this finite collection of nonzero univariate polynomials is finite. In a finite field take a multiplicative generator if the order exceeds $j$. Thus the clock and counter tests through the final block are faithful. Choose each coordinate on a block to have its intended scalar value and each projection to select the indicated blocks. Where an inverse is required it exists on the chosen blocks. Use the zero inverse on empty corners.

Map each block before the last isomorphically to two copies of its successor. As in Proposition~\ref{prop:threshold}, these assignments can be assembled across all occurrences of a branch. Set outgoing maps from the final block to zero. Use the joint left inverses on the images of all previous blocks and zero on the remaining complement. This respects \eqref{eq:intertwine}, including on the final block. The only failure is one instance of \eqref{eq:joint-injection}, with residual the projection onto the final line, of rank one.

The active dimension is $a_j=2^{j+1}-1$, and the start dimension is $2^j$. In particular $a_j\le3\cdot2^j$, as required. The entire interval of ambient dimensions
\[
                              [a_j,2a_j]
\]
is allowed by the external comparison. The first begins at one and $a_{j+1}=2a_j+1$. Thus every positive width occurs, with $j\le d$.

If the computation accepts at time $t$, use the same construction for $j<t$. For $j\ge t$ stop at time $t$ with a final block of dimension $2^{j-t}$. That block requires no outgoing transition, giving an exact solution. Now the active dimensions are
\[
                      2^{j-t}(2^{t+1}-1),\qquad j\ge t .
\]
The first is the same as in the old construction at $j=t$, and subsequent ones double. Again the intervals cover all widths, with no gap at the transition. The required scalar order just has to exceed the number of steps used, at most $d$. The stated finite-field condition suffices in every case.
\end{proof}

The choice of multiplicities has two separate roles. It lets a fixed positive fraction of all dimensions start the computation, and it makes the loss from a single unresolved boundary exactly one. If we had instead used one-dimensional blocks for all times with a positive fraction required at the start, long truncations could not satisfy the dimension condition.

\subsection{A calculus for computations with errors}

Consider any assignment to $\cE_{S,T}$ with residual ranks at most $e$. To avoid choosing nearby exact idempotents, we introduce a finite proof convention. In the rest of this section
\[
                         X\doteq Y
\]
means that we have a derivation of $\rk(X-Y)\le k e$ with an effectively computable nonnegative integer $k$. A derivation uses the following rules.
\begin{enumerate}
\item Input equations have cost one. Formal polynomial identities in the given characteristic cost zero.
\item Reversal costs nothing additional. Addition or chaining adds the costs. Multiplication on one or both sides by a common matrix does not increase the cost.
\item Horizontal and vertical assembly of blocks adds the costs. Multiplication of two approximate identities, in the sense $X\doteq Y$ and $A\doteq B$ imply $XA\doteq YB$, adds them as well.
\item From $XY\doteq I_d$ infer $YX\doteq I_d$ at the same cost when both matrices are $d$ by $d$.
\end{enumerate}
These rules follow from Lemma~\ref{lem:rank}. In particular the last rule applies to the full identity. It is not applied directly to a projection of unknown rank. The costs depend on the length of the derivation, and no limiting argument or uniform bound in the running time is assumed.

In any calculation involving only active variables we may replace the action of $E$ on either side by the identity, at a computable cost. For example $X\doteq EXE$ gives
\[
                EX\doteq E^2XE\doteq EXE\doteq X .
\]
The same rule on the right follows in the reverse order. A branch idempotent satisfies $P_b P_s\doteq P_b$ in its own state and $P_b P_s\doteq0$ otherwise, by expanding the definition of $P_s$. We use these elementary consequences of the rules throughout the next argument. Treat $U^0$ as $E$ in the active algebra.

\begin{lemma}[Cancellation on the start]\label{lem:cancel}
Suppose $P^2\doteq P$, $D\doteq PDP$, and $B D\doteq P$. Then some matrix $B'$ given by an explicit expression satisfies $D B'\doteq P$. In particular if $X P\doteq X$ and $X D\doteq0$, then $X\doteq0$.
\end{lemma}
\begin{proof}
Set $B'=PBP$. We have $B'D\doteq P$. The expansions of $(I_d-P)D$ and $B'(I_d-P)$ give zero up to the displayed rules. Hence
\[
       (B'+I_d-P)(D+I_d-P)\doteq I_d .
\]
Use the square-matrix rule, expand the reversed product and cancel $I_d-P$ to get $D B'\doteq P$. The last assertion follows from $X\doteq XP\doteq XDB'\doteq0$.
\end{proof}

Observe that $P$ need not be a projection at the given assignment. All words in this proof are ordinary matrix expressions. In particular we can effectively cancel a right factor in the approximate corner by first obtaining a left inverse, a step where finite matrix size is essential.

\subsection{Induction on a rejecting trace}

Let a fixed characteristic have a rejecting run of length $l$. Write $s_j$ for its state, $a_j$ for the scalar value of the additive register, and $h_i(j)$ for the natural counters at time $j$. Here the notation $a_j$ is local to this trace. We will derive $P\doteq0$ from it. An index $\alpha\in\{1,2\}^j$ records the successive choices of components of the jointly injective pairs. No choice of a nonzero individual path is needed.

At time $j$ we construct matrices $X_\alpha,Y_\alpha$ satisfying
\begin{align}
 X_\alpha&\doteq P_{s_j} X_\alpha P,\qquad
              \sum_{\alpha}Y_\alpha X_\alpha\doteq P,\label{eq:inv-start}\\
 U X_\alpha&\doteq X_\alpha U,\qquad
 C X_\alpha\doteq X_\alpha U^j,\label{eq:inv-clock}\\
 A X_\alpha&\doteq a_j X_\alpha,\qquad
 Z_i X_\alpha\doteq X_\alpha U^{h_i(j)}.\label{eq:inv-reg}
\end{align}
At time zero use $X_\varnothing=Y_\varnothing=P$. The start equations, commutations and idempotence give all the identities. The coefficient $a_j$ is computed modulo the characteristic and hence has no cost as a scalar identity.

\paragraph{Obtaining the inverse for time $j>0$.}
Every branch at $s_j$ has the nonreturn guard. Summing its inverse identities gives a matrix $N_j$ with
\[
                         N_j(C-E)P_{s_j}\doteq P_{s_j}.
\]
Indeed one may use the sum of the corner inverses, since the cross terms vanish by branch orthogonality and commutation with $C$. This remains a derivation when $s_j$ is the reject state, for which the projection is also required to vanish. Put
\[
                         D_j=P(U^j-E)P .
\]
The support and commutation rules give
\[
                   (C-E)X_\alpha\doteq X_\alpha D_j.
\]
Multiplying by $N_j$ and then by the left inverses in \eqref{eq:inv-start} gives
\begin{equation}\label{eq:new-inverse}
          \left(\sum_\alpha Y_\alpha N_j X_\alpha\right)D_j
                        \doteq P .
\end{equation}
By Lemma~\ref{lem:cancel}, $D_j$ can now be cancelled on the right of any matrix supported on the right by $P$. Keep this certificate for later tests, even when the computation leaves the current state.

\paragraph{Choosing the branch.}
Suppose $j<l$. If the tested counter is zero, then \eqref{eq:inv-reg} gives $(Z_i-E)X_\alpha\doteq0$. On a wrong branch with nonzero guard, project by $P_b$ and use its corner inverse to obtain $P_b X_\alpha\doteq0$. If the counter has value $h>0$, a wrong zero branch gives
\[
           0\doteq P_b(Z_i-E)X_\alpha
                \doteq P_b X_\alpha D_h .
\]
Use \eqref{eq:new-inverse} from time $h$, which is available by \eqref{eq:step-bound}, including when $h=j$. Thus $P_bX_\alpha\doteq0$ in this case too. For the additive register test the scalar is $a_j+1$. When it is zero the argument with the corner inverse applies. Otherwise cancel its nonzero scalar value on the wrong zero branch. Multiplication by this inverse has no rank cost. These checks handle all conditionals. Since the branch projections sum to the state projection, $P_b X_\alpha\doteq X_\alpha$ for the intended branch $b$.

\paragraph{Taking the next step.}
For $i=1,2$ use
\[
 X_{\alpha i}=L_{bi}X_\alpha,\qquad
 Y_{\alpha i}=Y_\alpha R_{bi}.
\]
Their supports follow from those of the transition maps, and
\[
 \sum_{\alpha,i}Y_{\alpha i}X_{\alpha i}
     \doteq\sum_\alpha Y_\alpha P_b X_\alpha
     \doteq P .
\]
The coordinate identities follow by \eqref{eq:intertwine}. For example, for an increment the relevant expression becomes
\[
     L_{bi} U Z_k X_\alpha
           \doteq L_{bi} X_\alpha U^{h_k(j)+1}.
\]
For a decrement the positive exponent permits cancellation of one $U$ by the inverse variable. Explicitly
\[
    U^{-1}X_\alpha U^{h}
       \doteq U^{-1}U X_\alpha U^{h-1}
       \doteq X_\alpha U^{h-1}.
\]
This gives the induction with both the initial counting phase and all later states.

\begin{proposition}[Finite rejection bound]\label{prop:reject}
Given a rejecting trace at a prime $p$ one can compute an integer $K_p>0$ such that every dimension-$d$ assignment of matrices over any field of characteristic $p$ satisfies
\[
                           d\le K_p\Def_{\cE_{S,T}}(X).
\]
\end{proposition}
\begin{proof}
At time $l$, $P_{s_l}\doteq0$, so \eqref{eq:inv-start} gives $P\doteq0$. Now use the two equations \eqref{eq:ineq}. If $k$ is the cost of $P\doteq0$, the first yields $E\doteq0$ at cost $1+3k$ and the second yields $I_d\doteq0$ at cost $1+2(1+3k)$. Take this last integer for $K_p$.

To make the computation of $k$ precise, use a separate equality at every substitution in the derivation, beginning with the empty path. For each time write out the $2^j$ paths in \eqref{eq:inv-start}--\eqref{eq:inv-reg}. Expand a state as the sum of its listed branches. Insert on each path the common inverse from \eqref{eq:new-inverse} when needed, using the preceding cancellation lemma and the displayed products. Sum costs over paths at the stated sums. All expansions use only finitely many branch names and integer exponents bounded by $l$. Alternatively, enumerate derivations by the four rules until the line $P\doteq0$ appears. Use expressions in the free associative algebra over $\FF_p$ and expand polynomial identities by words. Every matrix used in the above derivation is such an expression, including the guard inverses as variables and scalar inverses as elements of $\FF_p$. Equality of the expanded word lists is decidable. This enumeration halts by the explicit derivation, giving another effective choice of the same kind of bound.
\end{proof}

The computation uses no estimate on the order of $U$ over a field of unknown cardinality. Only one inverse certificate for each power through the finite time horizon was needed. This also explains why the argument gives no positive bound when the computation continues forever.

\section{Descent and the simultaneous theorem}\label{sec:descent}

We have constructed matrix solutions over fields whose sizes may depend on $d$. We now pass to the specified fields both for exact and for approximate representations. All changes to the width are made explicit.

\subsection{Additive semigroups of widths}

For any fixed matroid over a fixed field the exact widths are closed under addition, since direct sums preserve all exact rank identities. We use two elementary facts about such sets.

\begin{lemma}\label{lem:gcd}
If a finite list of positive integers has greatest common divisor one, its nonnegative sums include every sufficiently large integer. Given the list an upper bound on the exceptions is computable.
\end{lemma}
\begin{proof}
Let $a$ be the first integer. The attainable residues modulo $a$ form a subgroup because a nonempty additive submonoid of a finite group contains the inverse of each member, by repeated addition. The gcd hypothesis and B\'ezout's identity give all residues. Enumerate nonnegative sums until a representative $s_j$ has occurred for each residue $j$. Every integer at least $\max_j s_j$ is the corresponding representative plus a nonnegative multiple of $a$.
\end{proof}

More generally, if any exact widths exist, their gcd is the gcd of some finite sublist. This follows by adjoining widths whenever the current gcd decreases, which can occur only finitely often. Dividing by that gcd in the lemma shows that all large multiples of it occur. This observation alone does not give an algorithm for computing the gcd or the first width of a nonempty spectrum.

\begin{proposition}\label{prop:exact-m}
Suppose $\cE$ admits exact solutions of sizes $h,h+1$ over a finite field $K$. Then $M(\cE)$ has exact representations over $K$ at every sufficiently large width. A threshold can be computed from $|K|,D,h$.
\end{proposition}
\begin{proof}
Choose $l$ with $|K|^l>D(h+1)$. Extend both solutions to the extensions of degrees $l$ and $l+1$. Part~1 of Theorem~\ref{th:transfer} and restriction of scalars give widths
\[
               lh,\quad l(h+1),\quad (l+1)h,\quad (l+1)(h+1).
\]
The gcd of the first two is $l$, that of the next two is $l+1$. Apply Lemma~\ref{lem:gcd}.
\end{proof}

There is a reason to use both degrees. At a single degree $l>1$, the argument would yield only multiples of $l$, even if one starts with a whole interval of matrix sizes.

\subsection{Controlling the error at every width}

\begin{lemma}\label{lem:log}
Suppose for an integer $B\ge2$, every finite extension $L$ of $K$ and every integer $h\ge1$ satisfying $|L|>Bh$, we have a representation over $L$ at width $h$ with absolute defect at most one. Here $K$ is a finite field. Then $K$ admits representations at every width $d$ with defect at most
\[
                 4\left\lceil\log(Bd+1)\right\rceil
\]
for a simple rank-three matroid.
\end{lemma}
\begin{proof}
Let $l=\lceil\log(Bd+1)\rceil$ and write $d=lh+r$ with $0\le r<l$. If $h>0$, the degree-$l$ extension has size at least $2^l>Bd\ge Bh$. Take the width-$h$ representation there and restrict scalars. The width becomes $lh$ with defect at most $l$. If $r>0$, represent every point by the same $r$-space in a new summand. All nonempty sets then have dimension $r$, so the absolute defect of this summand is at most $2r$. The resulting width is $d$ with defect at most $l+2r$. If $h=0$ use only the latter summand. These estimates imply the asserted bound.
\end{proof}

We used a constant four to avoid attention to small widths. The logarithm arises from the degree of the field extension used for genericity. The estimate does not exclude a smaller error obtained by a different choice of configurations over the original finite field.

\subsection{Proof of Theorem~\ref{th:joint}}

Use the single matroid $M=M(\cE_{S,T})$. If it is represented exactly in positive width, Theorem~\ref{th:transfer}(2) recovers an exact solution at that width over the same field. Lemma~\ref{lem:halt} forces its characteristic to belong to $S$. Conversely at $p\in S$, Proposition~\ref{prop:threshold} supplies two consecutive sizes $d_p,d_p+1$ over $\FF_p$. Proposition~\ref{prop:exact-m} proves that every sufficiently large width is available over $\FF_p$. Extending scalars gives these widths over every field of characteristic $p$.

At a prime $p$ outside $T$, let $e$ be the absolute defect of any representation of width $d$. Recovery gives residual ranks at most $Ce$ and the finite rejection calculation gives
\[
                     \frac{e}{d}\ \ge\ \frac{1}{CK_p}.
\]
The two integers on the right can be computed respectively from the construction and a rejection trace. This bound is uniform across extensions and dimensions.

For every other characteristic, including zero, Proposition~\ref{prop:small} supplies matrices of each size with defect at most one over infinite fields. Apply the forward direction of incidence transfer. This gives the stated error at every width with each basis exact. Over finite fields the same argument works in size $h$ as soon as the cardinality exceeds $Bh$ with $B=\max(D,3)$. Apply Lemma~\ref{lem:log}. Its bound is at most $C_M\log(2d)$, for instance with
\[
                   C_M=4\big(2+\lceil\log(B+1)\rceil\big).
\]
This proves all parts of Theorem~\ref{th:joint}. Taking $T=\PP$ proves the sufficiency in case (i) of Theorem~\ref{th:class}.\hfill$\square$

\subsection{An exact width lower bound for the matroid}

At an admitted prime, every exact representation over the prime field has width at least $d_p$. This follows by recovery at the same width. The formula for $d_p$ makes this restriction quantitative. Even discarding the Frobenius orbit contribution gives
\[
                          d_p\ge t+1,
\]
because every summand in $s_t(m_*)$ is at least one. The upper bound on the matroid threshold obtained by the preceding semigroup argument depends on $d_p$ and the combinatorial data of the matroid. It need not agree with the threshold for the equations.

For illustration suppose an input is accepted at time $t=3$ in characteristic two. Then $2^2-1=3$ does not suffice for the nonreturn guard and $r=3$. One has $s_3(1)=4>3$ and $s_3(2)=5\le6$, so $m_*=2$ and $d_2=15$. Over $\FF_8$ take the four blocks of dimensions $2,1,1,1$ and use a scalar of order seven. Restriction to $\FF_2$ gives the active model of dimension fifteen. This calculation concerns a trace of the indicated duration, independently of the time overhead of any particular enumeration algorithm. The geometry may require additional scalar extension even for this short run.

\section{Prescribing both spectra when zero occurs}\label{sec:zero}

Assume $S\subseteq T$ with $S$ cofinite. Let
\[
                m=\prod_{p\notin S} p,\qquad
                n=\prod_{p\notin T} p ,
\]
where the ranges contain only primes and the empty product is one. Thus $n\mid m$. The equation $mX=I$ realizes the desired exact prime spectrum together with zero. The issue is to remove some of its obstructions to approximate representation while preserving the others. We use a second corner which can hold approximate solutions but no exact solution in positive dimension.

\subsection{A centralizer obstruction}

The following system has no positive finite-dimensional model over any field. Include a two-sided inverse for $S$ and impose

\[
 SX=X^2 S,\qquad AX^2=X^2A,\qquad (AX-XA)B=I.
\]

Conjugation by $S$ identifies the centralizers of $X$ and $X^2$. The former is contained in the latter, so equality of dimensions makes them equal. Hence $A$ commutes with $X$, a contradiction.

At every width $t$ let $X$ be the nilpotent forward shift on $t$ consecutive positions and $A$ projection onto the odd positions. The commutator is a shift with weights $\pm1$ and rank $t-1$. Choose $B$ giving a right inverse on its image and zero on a complement. The last residual has rank one. The two chains of $X^2$ can be joined by one arrow to make an operator conjugate to $X$ (no change for $t=1$). Use the resulting conjugator for $S$. The first residual has rank at most one, and the middle equality holds exactly.

For explicit formulas use the basis $e_1,\ldots,e_t$ and put $Xe_i=e_{i+1}$ for $i<t$ and $Xe_t=0$. Write $\epsilon_i=1$ for $i$ odd and zero otherwise. Then
\[
              (AX-XA)e_i=(\epsilon_{i+1}-\epsilon_i)e_{i+1}
                      \quad (i<t).
\]
The weights are nonzero even in characteristic two. Take $B e_1=0$ and send $e_{i+1}$ to $(\epsilon_{i+1}-\epsilon_i)^{-1}e_i$. The product is identity except on the first basis vector. For the conjugator put the odd indices first in increasing order and then the even indices in increasing order. The permutation matrix $S$ sending the old ordered basis to this list satisfies
\[
                         \rk(SXS^{-1}-X^2)\le1.
\]
Only the transition between the two lists adds a new arrow. Thus all residual ranks claimed above are achieved over the prime field without any choice of a generic parameter. In this subsection the symbol $S$ in the equations denotes a matrix and is unrelated to the prime set.

\subsection{Two independent corners}

Introduce an idempotent $J$ with complement $J'=I-J$. In the $J$ corner require $mY=J$. In the $J'$ corner place the centralizer equations, including the two inverse identities, with $J'$ as the unit. For each corner variable require $Z=JZJ$ or $Z=J'ZJ'$ as appropriate. Impose a further equation
\begin{equation}\label{eq:outer}
                              nW=I
\end{equation}
on the ambient space. Denote this finite system by $\cE(m,n)$. All occurrences of integers are multiples of the indicated unit. In characteristic $p\mid n$ equation \eqref{eq:outer} alone has rank residual $d$ in every dimension $d$.

An exact solution has $\im J'=0$ by the centralizer obstruction, hence $J=I$. It exists precisely when $m$ is invertible as a scalar, which also implies that $n$ is invertible. One can then take $Y=m^{-1}I$, $W=n^{-1}I$ and all second-corner variables zero. Thus every positive matrix size works in these characteristics, including zero. If only $n$ is known to be invertible take $J=0$, $Y=0$, and the shift construction in the whole second corner. This gives defect at most one at every dimension.

\begin{proof}[Proof of Theorems~\ref{th:zero} and~\ref{th:class}]
Necessity follows from Lemma~\ref{lem:finite} and inclusion of the exact spectrum in the approximate spectrum. For sufficiency take $M(\cE(m,n))$. Exact recovery forces $m$ invertible. Conversely use the exact assignment just described and Theorem~\ref{th:transfer}(1), with Proposition~\ref{prop:exact-m} over finite fields. At an excluded approximate prime, recovery and \eqref{eq:outer} give normalized defect at least $1/C$. If $n$ is invertible, the shift assignment and the forward transfer give defect at most one at every width over infinite fields and over sufficiently large finite fields relative to the width. Lemma~\ref{lem:log} finishes the finite-field claim. This proves Theorem~\ref{th:zero} and taking $T=\PP$ gives the remaining case of Theorem~\ref{th:class}.
\end{proof}

\begin{example}
Take $m=30$, $n=5$. The resulting matroid admits all characteristics except $2,3,5$ exactly. Characteristics two and three admit approximation, while characteristic five has a uniform positive gap. In particular, over an algebraic closure of $\FF_2$ the best possible absolute defect at every width is exactly one. The improvement from merely small normalized error follows from integrality and the absence of any exact solution. This same integrality observation applies to every infinite field in an approximate but nonexact characteristic of either construction.
\end{example}

\section{Finite entropies recover a group}\label{sec:entropy}

The preceding two sections prove both spectral assertions without entropy. We now prove part~3 of Theorem~\ref{th:transfer} and Theorem~\ref{th:ent}. An important feature of the signed cycles is that they also force commutativity in a representation with arbitrary alphabets. This part of the proof does not assume the output maps at the points are linear or even given by a table on a prescribed finite space.

\subsection{From equalities of entropies to functions}

Suppose variables indexed by $M(\cE)$ satisfy the entropy identities with $\lambda>0$. Replace each alphabet by its support. All singletons have entropy $\lambda$, all pairs of distinct points have entropy $2\lambda$, and a basis has entropy $3\lambda$. Equality of joint entropy and the sum of singleton entropies gives independence. On a collinear triple of distinct points each pair determines the third, since the corresponding conditional entropy is zero. These familiar entropy tests follow from nonnegativity of relative entropy and the characterization of probability vectors of entropy zero, respectively.

On a supported triple $(a,b,c)$ from a line, write $p_a,p_b,p_c$ for the three respective marginal probabilities. Pairwise independence and determination imply that its joint mass is simultaneously
\[
                       p_a p_b=p_b p_c=p_c p_a .
\]
Every pair of letters from two of these supports occurs, since all probabilities on the supports are positive and the pair is independent. Cancelling in the display proves that the three variables are uniform with a common alphabet size. Every point of our configuration lies on such a line. Hence all are uniform on $q=2^\lambda$ letters, an integer greater than one. This gives the finite set interpretation used for partition representations \cite{Mat}. In particular, on a line each two-variable rule determining a third letter is Latin, meaning that with either input fixed it is a bijection in the other input. Injectivity follows from recovery in the opposite direction, and then cardinality gives surjectivity.

The basis $U,V,W$ has independent uniform letters $u,v,w$. Its entropy is already that of the entire matroid. Thus all variables are deterministic functions of these three letters. Every triple of letters occurs, and every equality derived from conditional entropy holds pointwise on this full Cartesian product. This last fact is needed below when comparing outputs at two different arguments.

\subsection{The identity triangle}

Let $F_1=f(u,w)$, $G_1=g(v,w)$, $H_1=h(u,v)$. There is a Latin decoder taking the first two outputs to the third. Fix a letter $w_0$ and use the bijections $f(\cdot,w_0),g(\cdot,w_0)$ to relabel the $F_1,G_1$ outputs by the $U,V$ alphabets. At $w_0$ the decoder is now exactly $h$. For each $w$ define permutations $f_w,g_w$ by the relabeled outputs. Then
\[
                         h(f_w u,g_w v)=h(u,v).
\]
Consider the subgroup $\Gamma$ of the product of the two permutation groups consisting of all pairs preserving $h$ in this way. If a pair fixes one first-coordinate letter $u_0$, then
\[
                        h(u_0,g v)=h(u_0,v)
\]
for every $v$, so it fixes all second-coordinate letters. In turn it fixes all first-coordinate letters. The analogous argument applies to a fixed second-coordinate letter. Thus both actions of $\Gamma$ are free. The $q$ pairs $(f_w,g_w)$ are distinct by Latinness in $w$. A free action on a set of size $q$ has order at most $q$. It follows that $\Gamma$ has order $q$, both actions are regular and all its elements arise this way.

Choose origins on both alphabets and label the translate by $\gamma$ of each origin with the element $\gamma^{-1}$. Under these identifications the action by $\eta$ is right multiplication by $\eta^{-1}$, since $(\eta\gamma)^{-1}=\gamma^{-1}\eta^{-1}$. Label the $w$ alphabet by the corresponding right multipliers. The right diagonal action preserves $uv^{-1}$, and two pairs with equal $uv^{-1}$ differ by such a right translation. Hence its orbits are exactly the fibers of this expression. The $q$ orbits are distinguished by $h$ since $h(u,1)$ is a bijection. We may therefore relabel to obtain
\begin{equation}\label{eq:group}
              F_1=uw,\qquad G_1=vw,\qquad H_1=uv^{-1}.
\end{equation}
No interchange of factors has been made. We retain multiplicative notation until commutativity has been proved.

\subsection{Comparing the direction labels}

Call two functions on a common domain equivalent, written $\sim$, if one is obtained from the other by a bijection of outputs. All alphabet relabelings are made independently for the different points. For each $F_a$ normalize $F_a(1,w)=w$. Set $z=F_a(u,w)$ and compare the arguments
\[
                     (u,v,w),\qquad (1,vwz^{-1},z).
\]
They have the same $F_a$ and $G_1$ values. The declared triangle with $H_a$ therefore gives $H_a(u,v)=H_a(1,vwz^{-1})$. The left side is independent of $w$. The right side uses a bijection in its second argument, so $wz^{-1}$ depends only on $u$. It follows that
\[
                  F_a=\phi_a(u)w,\qquad H_a\sim\phi_a(u)v^{-1}
\]
for a permutation $\phi_a$ fixing $1$. The second relation follows by labeling $H_a(1,x)$ with $x^{-1}$. In the same way, normalize $G_b(1,w)=w$ with first argument $v=1$. Comparing $(u,v,w)$ with $(uwz^{-1},1,z)$ for $z=G_b(v,w)$ gives
\[
                  G_b=\psi_b(v)w,\qquad H_b\sim u\psi_b(v)^{-1}
\]
for a permutation $\psi_b$ fixing $1$.

On a product triangle the decoder has a value at $(xw,yw)$ independent of $w$ for $x=\phi_L(u)$ and $y=\psi_R(v)$. Both $x,y$ vary freely. The same orbit calculation as for \eqref{eq:group} applies to its decoder. Thus
\begin{equation}\label{eq:prod-group}
                     H_{LR}\sim\phi_L(u)\psi_R(v)^{-1}.
\end{equation}

\begin{lemma}\label{lem:aut}
Suppose $f,g,f',g'$ are permutations of a group fixing $1$. Then
\[
            f(u)g(v)^{-1}\sim f'(u)g'(v)^{-1}
\]
if and only if one group automorphism postcomposes both $f,g$ to give $f',g'$ respectively.
\end{lemma}
\begin{proof}
Let $\tau$ be the output bijection. Substitution at $(1,1)$ shows $\tau(1)=1$. Putting $v=1$ and then $u=1$ gives
\[
      \tau(f(u))=f'(u),\qquad \tau(g(v)^{-1})=g'(v)^{-1}.
\]
The two inputs $f(u)$ and $g(v)^{-1}$ range independently over the group, so the original relation asserts precisely $\tau(xy)=\tau(x)\tau(y)$. A bijective homomorphism preserves inverses, proving both postcomposition formulas. The converse uses the automorphism itself as relabeling.
\end{proof}

Every product and every padding label has both copies. Applying Lemma~\ref{lem:aut} to $(\phi_c,\mathrm{id})$ and $(\mathrm{id},\psi_c)$ shows that $\phi_c$ and $\psi_c$ are inverse automorphisms for each such $c$. In \eqref{eq:prod-group} compare $(\phi_L,\psi_R)$ with $(\phi_{LR},\mathrm{id})$. Both entries in the latter pair are automorphisms, so both in the former are too. Every left and every right factor occurs in such a product, because both sets of symbols are nonempty and we included all ordered pairs. This explains the use of products that do not occur in the signed equations.

We can now choose a single output labeling for each direction yielding
\begin{equation}\label{eq:direction}
                     H_c=u\,P_c(v)^{-1}.
\end{equation}
Here $P_c=\phi_c^{-1}$ for a label with an $F$ copy and $P_c=\psi_c$ for one with a $G$ copy. These agree where both are defined. They are group automorphisms. Put $P_0(v)=1$ for $H_0=U$, a homomorphism as well. In particular $P_1$ is the identity. Applying $\phi_L^{-1}$ to \eqref{eq:prod-group} shows, with the first input already normalized, that
\[
                           P_{LR}=P_L\circ P_R .
\]
For uniqueness, a relabeling between two functions as in \eqref{eq:direction} must fix every value $u$ by setting $v=1$.

\section{Parallel lines and primary quotients}\label{sec:primary}

\subsection{Commutativity from a single vertex}

For two distinct directions with maps $P,Q$ in \eqref{eq:direction}, if $P(v)=Q(v)$ then $v=1$. Indeed the pair of direction outputs is a surjective map on the $q^2$ inputs $(u,v)$, by independence and full support. It is therefore bijective. The arguments $(P(v),v)$ and $(1,1)$ would give the same output when $P(v)=Q(v)$. This includes comparison with the zero label.

A left vertex depends only on $v,w$, and a right vertex only on $v,uw$, by the incidences of their vertical lines. Normalize their outputs at $v=1$ to $w,uw$ respectively, using Latinness. Denote their functions by $g(v,w)$ and $j(v,uw)$. On an edge of direction $P$, the decoder taking the direction and the left vertex to the right vertex is determined by the inputs with $v=1$. Those inputs give $(u,w)$ as the pair of values and $uw$ as the decoded value. Every pair occurs in that way. Consequently, for all $u,v,w$,
\begin{equation}\label{eq:latin}
                  j(v,uw)=u P(v)^{-1} g(v,w).
\end{equation}
First set $w=1$ to see that $j(v,u)=u s(v)$ with $s(v)=j(v,1)$. Substitution into \eqref{eq:latin} now yields
\[
                           g(v,w)=P(v)w s(v).
\]
Use the other edge at the same left vertex. Its label $Q$ differs from $P$ by the spacing of the cycle. For the function $t$ belonging to that right neighbor we have
\[
                           P(v)w s(v)=Q(v)w t(v).
\]
At $w=1$ this gives $t(v)=Q(v)^{-1}P(v)s(v)$. Hence $Q(v)^{-1}P(v)$ commutes with every $w$.

The values $Q(v)^{-1}P(v)$ exhaust the group. Indeed equality of two such values at $v,v'$ implies
\[
                   P(v)P(v')^{-1}=Q(v)Q(v')^{-1}.
\]
The maps are homomorphisms, so the direction test above gives $vv'^{-1}=1$. This proves injectivity, hence surjectivity by finiteness. We conclude that $\Gamma$ is abelian. A single left vertex suffices, which is one purpose of including a tautological equation even when the input system might have no genuine comparisons.

\subsection{Signed sums of endomorphisms}

Write $\Gamma$ additively. For every left vertex its value has the form $w+t_{\rm left}(v)$, and at every right vertex it has the form $u+w+t_{\rm right}(v)$. Equation~\eqref{eq:latin} reads
\[
                          t_{\rm right}=t_{\rm left}-P
\]
as an equality of functions of $v$. Sum around a cycle with the alternating signs. The height functions cancel, and the padding labels cancel since each appears with opposite signs at the two occurrences. The result is exactly the required signed sum of direction maps.

Crucially, the maps $P$ are in the endomorphism ring of $\Gamma$ by the direction argument. This ring has pointwise addition and composition for multiplication. Distributivity holds because the elements are additive. The height functions did not have to be additive. For each original variable the two share sums coincide. Ordered products are correct by \eqref{eq:prod-group} and its normalized form. Consequently the original equations hold in $\End(\Gamma)$ with the identity endomorphism as unit.

\subsection{Recovering the exponents}

For a prime divisor $p$ of $q=|\Gamma|$, let $\Gamma_p$ be the subgroup of elements annihilated by some power of $p$. Every endomorphism preserves $\Gamma_p$ and each $p^j\Gamma_p$. It therefore acts on
\[
                V_p=\bigoplus_{j\ge0}
                        p^j\Gamma_p/p^{j+1}\Gamma_p .
\]
The sum is finite after discarding zero terms. Every quotient is a vector space over $\FF_p$, since it is killed by $p$. All induced endomorphisms are $\FF_p$-linear. The assignment to the whole direct sum respects identity, sums and composition. By primary decomposition of finite abelian groups and telescoping of the quotient orders,
\[
 p^{\dim_{\FF_p}V_p}
   =\prod_{j\ge0}|p^j\Gamma_p/p^{j+1}\Gamma_p|
   =|\Gamma_p|=p^{v_p(q)} .
\]
Thus the equations have an exact solution over $\FF_p$ in dimension $v_p(q)$. This proves the remaining part of Theorem~\ref{th:transfer}.

One could retain only the first quotient $\Gamma_p/p\Gamma_p$ to detect a forbidden prime, but this would discard dimension information. For example $\ZZ/p^k\ZZ$ contributes one dimension in its first quotient and $k$ over all layers. The distinction allows the following quantitative consequence.

\begin{corollary}\label{cor:val}
For a matroid in Theorem~\ref{th:joint}, any entropic alphabet size $q$ satisfies
\[
                         p\in S \quad\text{and}\quad v_p(q)\ge d_p \qquad\text{for every }p\mid q,
\]
where $d_p$ is the threshold of Proposition~\ref{prop:threshold}.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{th:transfer}(3), Lemma~\ref{lem:halt} and Proposition~\ref{prop:threshold} successively.
\end{proof}

\subsection{Converse at sufficiently large exponents}

A multilinear representation of width $d$ over $\FF_p$ gives a finite entropy realization at scale $\log(p^d)$. Use the row forms on one uniform input in their common source. The output on any subset is uniform on the image of its joint linear map, which has size $p^{d r(B)}$. This proves the entropy identity including the scale. In addition, if two independent copies of possibly different realizations of the same matroid are given, pair their outputs at each point. Joint entropies of the paired variables add on every subset, so the scales add.

\begin{proof}[Proof of Theorem~\ref{th:ent}]
The necessity follows from recovery of the primary quotients. For Theorem~\ref{th:joint} use Corollary~\ref{cor:val}. For Theorem~\ref{th:zero} the scalar equation in the exact corner excludes every prime outside $S$. If $b=\prod_{p\mid b}p^{a_p}$ with all indicated primes in $S$, choose $t$ large enough that each width $ta_p$ admits a representation over $\FF_p$. This works for all sufficiently large $t$ by the prime-field assertion, since the list is finite. Use independent uniform inputs for the primes and pair the outputs. The resulting scale is
\[
                      \sum_{p\mid b}ta_p\log p=\log(b^t).
\]
This proves the remaining implication, and the assertion for some exponent follows immediately.
\end{proof}

In fact the argument produces all $q$ whose prime factors belong to $S$ and whose positive valuations exceed the respective individual thresholds for the matroid. The distinction between the necessary matrix threshold and the sufficient geometric threshold leaves open questions for small exponents. A basic restriction independent of the computation follows from any long line. If $l$ points lie on one line, then $l\le q+1$ for an entropic realization on $q$ letters. Indeed their outputs are functions on the uniform $q^2$ ordered pairs at two fixed points. The mean-zero real functions of each output form a subspace of dimension $q-1$ in the $(q^2-1)$-dimensional mean-zero space of that pair. Independence makes these $l$ subspaces pairwise orthogonal. Hence $l(q-1)\le q^2-1$ as asserted.

\section{Computability consequences}\label{sec:logic}

In this section an input matroid can be given by its table of ranks or an equivalent finite encoding. We distinguish two quantifier patterns. In the first, a matroid is fixed and a prime is the input. In the second, the matroid itself varies. A property is c.e.-complete if it is c.e.\ and every c.e.\ set reduces to it by a computable map preserving both answers. We use the usual halting problem for the lower bounds, as in elementary computability theory \cite{Soare}.

\subsection{Two columns of primes}

Fix an effective numbering $(\varphi_i)_{i\ge0}$ of programs and let
\[
                   \mathcal H=\{i:\varphi_i(i)\text{ halts}\}.
\]
Write the ordered primes in two columns, taking the first prime in column one, the second in column two, and so on. Denote the two entries of row $i$, starting at row zero, by $p_i,q_i$. Consider
\[
                S=\{p_i:i\in\mathcal H\},\qquad
                T=\PP\setminus\{q_i:i\in\mathcal H\}.
\]
These sets satisfy the hypotheses of Theorem~\ref{th:joint}. Fix its matroid $M_*$. The whole dependence on a variable index $i$ is then
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Input prime & Exact & Approximate\\
\midrule
$p_i$ & $i\in\mathcal H$ & always\\
$q_i$ & never & $i\notin\mathcal H$\\
\bottomrule
\end{tabular}
\end{center}
This proves c.e.-completeness of the exact prime set and co-c.e.-completeness of the approximate prime set of one matroid. The encoding of an index as a prime only needs to be computable. We make no time bound for the reductions.

Theorem~\ref{th:ent} implies for this same $M_*$ that the question whether some positive power of a given prime can occur as its common entropic alphabet size is c.e.-complete. In contrast, an \emph{individual} alphabet size can be tested by exhaustive finite search. Indeed by the uniformity argument one can enumerate all tables of the outputs on the uniform basis of three independent letters. For each set of rank $r$, the projection onto a basis thereof must be bijective on the corresponding $q^r$ output tuples, and the rest of the set must be determined by that basis. This can be tested by integer counts alone. More precisely one tests that each of the $q^r$ basis combinations occurs exactly $q^{3-r}$ times and determines every other output in the set. These conditions are sufficient for the entropy values as well.

\begin{corollary}\label{cor:nobound}
For $M_*$ there is no total computable function of $p$ bounding the least exact width over $\FF_p$ whenever such a width exists. Nor is there such a bound for the least positive exponent in an entropic alphabet of size $p^t$ when it exists.
\end{corollary}
\begin{proof}
Either bound would turn the corresponding finite searches into decision procedures. The field assertion uses Lemma~\ref{lem:field}, so testing the prime field already decides whether any field of characteristic $p$ works.
\end{proof}

For normalized defect write
\[
       \delta_p(M)=\inf_{d,W}\frac{\Def_M(W,d)}{d}
\]
over the prime field. For a fixed prime this quantity can be approached by a decreasing computable sequence of rational upper bounds, by searching successive widths. We now see a different obstruction to a uniform search.

\begin{proposition}\label{prop:nogap}
There is no total computable positive rational function $g(p)$ with
\[
          \delta_p(M_*)>0\quad\Longrightarrow\quad
          \delta_p(M_*)\ge g(p).
\]
\end{proposition}
\begin{proof}
Given such $g$, enumerate all primes for which some width over $\FF_p$ has normalized defect strictly less than $g(p)$. The resulting prime set would be precisely $T$, using Lemma~\ref{lem:field}. This contradicts the second column of the table, since the complement of $\mathcal H$ is not c.e.
\end{proof}

This is consistent with Proposition~\ref{prop:reject}. A finite rejection trace is extra input. Searching for it can take arbitrarily long and fails to terminate at each approximately admitted prime. Positivity without a computable lower bound as a function of the prime alone is exactly the behavior required by the second column.

\subsection{The role of the input matroid}

A decision problem with a promise has disjoint positive and negative instances within its promised class. For the following c.e.\ upper bounds the enumerator need only be correct on that class. Our reductions always land within the promise.

\begin{theorem}\label{th:decisions}
Even for simple rank-three matroids promised to be approximately representable over every field, the following three questions are c.e.-complete.
\begin{enumerate}
\item Is there an exact multilinear representation over any field?
\item Is there one in a specified prime characteristic, even when the prime is fixed in advance?
\item Is there an entropic representation by finite random variables?
\end{enumerate}
The additional promise that over every infinite field each width admits absolute defect at most one is allowed.
\end{theorem}
\begin{proof}
For the lower bounds take a program and arrange that its associated prime enumerator lists no primes until it halts and thereafter lists all primes. Choose $T=\PP$ independently. The construction of Theorem~\ref{th:joint} produces a finite matroid from the program text without running the program to completion. If the program halts, all primes occur exactly and entropic representations exist by Theorem~\ref{th:ent}. If it never halts, the exact spectrum is empty, including zero, and no alphabet size greater than one is possible. Both outputs meet the two promises.

The first two upper bounds follow from Lemma~\ref{lem:finite}. For the third we spell out why a search using uniform tables suffices even for an arbitrary simple matroid, where some points might be on no three-point line. On a circuit $D$ of size at least three, every deletion is an independent set determining the whole circuit. The joint mass of a supported tuple of letters equals the product over any such deletion. Comparing two deletions shows equality of the two omitted marginal probabilities. Pairwise independence allows any two letters on distinct points of the circuit, proving uniformity on every point in a circuit. The common entropy scale gives the same number $q$ of letters at all such points. A point on no circuit is a coloop, contributing a free unit of rank. Replace such variables by independent uniform variables of the same size, or choose $q=2$ if all points are coloops. A basis is now independent and uniform, and determines the entire configuration. Searching the output tables for successive $q$ and testing uniform basis projections and determination as above is a semidecision procedure.
\end{proof}

\subsection{Every prime and infinitely many primes}

For a property of finite inputs we use $\Pi^0_2$ for a description of the form $\forall n\,\exists k\,R(x,n,k)$ with $R$ computable. Consider first the question whether \emph{every} positive characteristic works exactly. It has this form by testing a witness to exact representation in the $n$th prime characteristic. Every $\Pi^0_2$ predicate of the displayed form reduces to it. On input $x$ enumerate the $n$th prime just when a witness $k$ is found, dovetailing all searches. Theorem~\ref{th:joint} with $T=\PP$ gives the reduction. Thus this property is $\Pi^0_2$-complete even with the stronger promise of Theorem~\ref{th:decisions}.

One can ask instead if the exact spectrum is infinite. The upper bound uses witnesses to $n$ distinct prime characteristics for every $n$. For the lower bound, enumerate the $n$th prime once witnesses have been found for all inputs $0,\ldots,n$. If a least failing input exists the resulting set is finite. Otherwise it is all primes. This proves the same completeness assertion for infinitude. In both reductions zero is excluded by construction.

The general approximate spectrum has the elementary upper bound $\Pi^0_2$ on membership of a prime, by requiring a finite witness to normalized error below $1/n$ for each $n\ge1$. By Lemma~\ref{lem:field} the witnesses may be taken over the prime field. Our co-enumerable examples do not decide if this upper bound is attained for a single matroid. They also do not give a general semidecision procedure for failure of approximation.

\section{A consequence for linear rank inequalities}\label{sec:cone}

The gap obtained from rejection can be expressed without any hypothesis on the dimensions of the individual subspaces. This gives a linear inequality, with coefficients computable from the rejection, separating a prescribed matroid from subspace arrangements of that characteristic. Dougherty, Freiling and Zeger \cite{DFZ} give characteristic-dependent linear rank inequalities. Das and Rai \cite{DR} construct networks with prescribed finite or cofinite characteristic conditions for a rational linear coding rate and derive families of characteristic-dependent inequalities. We are interested here in the dependence of a separating coefficient on a variable prime for a fixed number of subspaces.

\subsection{A linear measure of deviation from a rank ray}

Fix one of the constructed matroids $M$, and put $N=|E(M)|$. For each nonempty subset $A$ let $\mathcal B_A$ be the set of all bases of the restriction to $A$. Denote any one of them by $B_A$. Given a subspace arrangement with arbitrary dimensions, write $h(A)$ for the dimension of the sum on $A$ and $h_i=h(\{i\})$. Define
\begin{align}
 \Delta(h)={}&
 \sum_{\substack{B\subseteq E(M)\\ B\ {\rm independent}}}
           \left(\sum_{i\in B} h_i-h(B)\right) \notag\\
 &+\sum_{\varnothing\ne A\subseteq E(M)}
            \sum_{B\in\mathcal B_A}\big(h(A)-h(B)\big). \label{eq:delta}
\end{align}
Both sums have nonnegative terms by subadditivity and monotonicity. All coefficients are integers. At the matroid rank function $r$ the value is zero.

Make a graph on the points by joining two of them if they lie together on a line with at least three points. This graph is connected in our construction. All $F,G,H$ points and the left vertices lie on the three axis lines meeting the coordinate points. The right vertices are joined to $V$ on the right vertical, which also contains $F_1$. Thus even when a signed equation is empty its new points cause no disconnected component.

\begin{lemma}\label{lem:ray}
For each point $i_0$ put $d=h_{i_0}$. Then
\[
                          |h_i-d|\le2(N-1)\Delta(h).
\]
If $d>0$, there is a width-$d$ arrangement over the same field with absolute defect at most
\[
                 A_M\Delta(h),\qquad A_M=2+2(N+3)(N-1).
\]
\end{lemma}
\begin{proof}
Let $i,j,k$ be distinct collinear points and $L=\{i,j,k\}$. For any pair $\{i,k\}$ in $L$,
\[
    |h_i+h_k-h(L)|\le\Delta(h)
\]
by using the independent-pair term and the basis-difference term. Comparing it with $\{j,k\}$ bounds $|h_i-h_j|$ by $2\Delta(h)$. A simple path in the connected graph uses at most $N-1$ edges. This proves the first estimate.

For a nonempty $A$, we similarly have
\[
              \left|h(A)-\sum_{i\in B_A}h_i\right|\le2\Delta(h).
\]
Its basis has at most three members. Subtracting $d\,r(A)$ therefore gives an absolute error at most $(2+6(N-1))\Delta(h)$. Change every singleton space to dimension $d$, by restriction or by adjoining extra directions in an enlarged ambient space. The total change in any sum is at most $\sum_i|h_i-d|\le2N(N-1)\Delta(h)$. Adding the two estimates proves the claim.
\end{proof}

\subsection{An excluded characteristic gives an inequality}

Let $\mathscr C_p$ be the closed conic hull of all subspace rank vectors on these $N$ names over fields of characteristic $p$. For $p=0$ use all characteristic-zero fields. Our arguments also work for a single fixed field of the indicated characteristic. If $p\in\ap(M)$, then $r\in\mathscr C_p$ by direct approximation and rescaling. Conversely if the normalized defect over all fields of that characteristic is bounded below by $\gamma>0$, Lemma~\ref{lem:ray} gives
\begin{equation}\label{eq:ineqsep}
                h_{i_0}\le (A_M/\gamma)\Delta(h).
\end{equation}
This is immediate if $d=0$ and otherwise follows by applying the lower bound to the repaired arrangement. Linearity and continuity extend \eqref{eq:ineqsep} to $\mathscr C_p$. Since $r(\{i_0\})=1$ and $\Delta(r)=0$, this excludes $r$ from the cone. We have proved
\[
                    r\in\mathscr C_p\quad\Longleftrightarrow\quad
                    p\in\ap(M)
\]
for these matroids, with a computable separating form at any prime having a rejection certificate.

\begin{corollary}\label{cor:cone}
There is a fixed integer $N$, a fixed integral linear form nonnegative on subspace ranks $\Delta$ and a fixed point $i_0$ such that the following prime set is c.e.-complete:
\[
  \big\{p:\text{some integer }b\ge1\text{ satisfies }
       h_{i_0}\le b\Delta(h)\text{ on }\mathscr C_p\big\}.
\]
There is no total computable positive integer function of $p$ bounding the least such $b$ on this set.
\end{corollary}
\begin{proof}
Use $M_*$. The set is the second-column primes with index in $\mathcal H$ as just proved. Suppose there were a total computable bound $b(p)$. Then
\[
                         h_{i_0}>b(p)\Delta(h)
\]
could be witnessed precisely at the complementary primes. A strict witness on the closed conic hull implies a strict witness on one actual arrangement, since a non-strict linear inequality valid on all arrangements would hold on the closed cone. Such a witness occurs over a finite extension of the prime field by the same minor argument as in Lemma~\ref{lem:finite}, allowing arbitrary singleton dimensions. We could enumerate all these primes by searching finite arrangements, a contradiction.
\end{proof}

The quantifier over coefficients matters. For any one fixed integer $b$, a violation in characteristic zero persists in almost all positive characteristics by specialization. In our example characteristic zero belongs to $\ap(M_*)$, so $r$ violates each individual bound and hence some actual arrangement violates it in characteristic zero. Thus any fixed $b$ works at only finitely many primes. The union over $b$ is nevertheless c.e.-complete. This is a second occurrence of a phenomenon already visible in the fixed-width discussion of Section~\ref{sec:fields}.

\section{Examples and further questions}\label{sec:examples}

\subsection{Infinite decidable and undecidable spectra}

Consider first
\[
               S=\{p\in\PP:p\equiv1\pmod4\}.
\]
Both this set and its complement are infinite by elementary arguments. Given a finite list of primes congruent to one with product $P$, the integer $4P^2+1$ is odd, greater than one and divisible by none of them. Every prime divisor of this number admits a unit of order four. Conversely, given a finite list of primes congruent to three with product $Q$, the integer $4Q-1$ has a prime divisor congruent to three outside the list. Thus the examples at the beginning of the paper can be obtained without any hypothesis about the distribution of primes.

Choose $T=S$ in Theorem~\ref{th:joint}. Approximation gains precisely characteristic zero. The constants from rejection can even be computed by a total algorithm on the primes after assigning an arbitrary value at each admitted prime, because membership of $S$ is decidable. With the same $S$, choose $T=\PP$ instead. Approximation now gains characteristic zero and every excluded prime. In particular, two matroids with the very same exact spectrum can disagree on approximation at infinitely many primes. Theorem~\ref{th:ent} says that the sets of bases admitting an entropic power still coincide for these two examples.

Next take $S=\varnothing$ and $T=\PP$. Every characteristic admits arbitrarily small normalized defects. No characteristic admits an exact multilinear representation, and no entropic representation exists. Nevertheless the matroid rank is a limit of rescaled finite entropy vectors. In fact choose any prime $p$ and the width-$d$ arrangements from the finite-field part of Theorem~\ref{th:joint}. A uniform source on the common input space gives random variables $Y_i^{(d)}$ with
\[
  \max_A\left|
   \frac{H(Y_i^{(d)}:i\in A)}{d\log p}-r(A)
  \right|\le\frac{C_M\log(2d)}{d}.
\]
All outputs can be taken individually uniform on $p^d$ letters, since the point maps are surjective by their prescribed dimensions. For comparison, the two-column example in Section~\ref{sec:logic} has exact entropy realizations at some prime powers and arbitrarily good rescaled approximations even at every first-column prime where there is no such power.

\subsection{What the constructions do not decide}

There are three natural refinements of the characteristic question.

\begin{enumerate}
\item \emph{Complexity of approximate spectra.} Can a matroid have a $\Pi^0_2$-complete approximate prime set? The finite rejection mechanism here excludes a prime by one finite trace. The general quantifier bound in Section~\ref{sec:logic} allows failure to require the exclusion of arbitrarily large candidate witnesses at some fixed precision.
\item \emph{Widths over small fields.} Can every pair in Theorem~\ref{th:joint} be realized with absolute defect bounded by a constant at each width over each fixed finite field in the approximate spectrum? A positive answer would require controlling the field-size cost, or avoiding it. The grid argument loses a logarithm because its polynomials include determinants of order proportional to the width.
\item \emph{Support sizes without powers.} Which multiplicatively closed sets of integers arise as exact alphabet sizes of entropic matroids? On our configurations the necessary prime support and the sufficiently large individual exponents are controlled. Neither a prime test alone nor the projection to a single primary quotient accounts for all small alphabet restrictions.
\end{enumerate}

These distinctions reflect three different operations in the proof. Stopping a computation incurs an error of small rank. Extending the field permits simultaneous avoidance of unwanted incidences. Taking products of independent realizations adds entropy scales. Each preserves some of the data of a representation while changing others.

\appendix
\section{A finite incidence check}\label{app:example}

We record a reproducible small instance of the geometry, including a controlled failure of an equation. It tests the independent choices on the two sides of a product and the possibility of perturbing just the closing edge. None of the proofs requires the outcome of this finite calculation.

\subsection{A projection and a nonprojection}

Use the one equation $X^2-X=0$ and for this example keep the product as a quadratic term, with no intermediate variables. The three signed lists, positives before negatives, are
\[
 \begin{array}{ll}
 \text{left versus right}&
      \displaystyle\sum_{i=0}^3 L_i-\sum_{j=0}^3 R_j,\\[4pt]
 \text{projection}&
      \displaystyle\sum_{i=0}^3\sum_{j=0}^3 D_{ij}-\sum_{i=0}^3 L_i,\\[4pt]
 \text{identity}&1-1 .
 \end{array}
\]
The label $D_{ij}$ denotes $L_iR_j$ with the order displayed. Use increasing indices, with $j$ changing first in the double sum. There are $8,20,2$ terms and the choices $m=6k+7$ give the respective half-lengths $55,127,19$. This gives $47+107+17=171$ padding labels. Together with the identity, the eight shares and the sixteen product labels we get $196$ nonzero labels. There are $985$ points. More explicitly, before adding the $402$ cycle vertices there are
\[
                     3+192+192+196=583
\]
axis points. Each vertical receives $201$ extra points. Thus the line at infinity, the horizontal axis, the left vertical and the right vertical have sizes
\[
                            198,\quad194,\quad395,\quad203.
\]
There are $192+192-1=383$ identity triangles, sixteen additional product triangles and $402$ edge triples. The total number of listed lines of length at least three is $805$.

Take the prime $p=1000000007$, whose primality can be checked by trial division up to $\lfloor\sqrt p\rfloor$. We give a particular specialization in $\FF_p$. Work first with scalar values $X=x$ for $x=0,1,2$. For every one of these three runs start the parameter generator at $s=3$. Each request makes the assignment
\[
                              s\gets s^2+5\bmod p
\]
and returns the new $s$. We use it only as a short specification of a finite list of integers. Its distribution is irrelevant.

\begin{enumerate}
\item Request $L_0,L_1,L_2$ in that order. Put $L_3=x-L_0-L_1-L_2$. Request $R_0,R_1,R_2$ and take $R_3=x-R_0-R_1-R_2$. Compute all $D_{ij}$ directly.
\item Use the listed order of the three cycles. For term number $a$, starting at zero, put it at $6a+2$ if positive and $6a+3$ if negative, with zero at its opposite edge. In increasing order of still-vacant positions in the first half request one padding value per position, using it also on the opposite edge.
\item After filling \emph{all} cycles request one initial height per cycle in the listed order. Define the $2m$ heights from the first $2m-1$ edge updates. As a check, the final value of $s$ after these $180$ requests is $831724958$.
\end{enumerate}

\subsection{Testing all triples by grouping lines}

For $U,V,W$ use the three coordinate rows. Take the following scalar projective rows, with the harmless rescaling of $F_a$ used for the degree estimate:
\[
\begin{array}{c|c}
 F_a & (1,0,a)\\
 G_b & (0,b,1)\\
 H_c & (1,-c,0)\\
 \text{vertex at index }i\text{ with height }t_i &
                  (i\bmod2,t_i,1)
\end{array}
\]
The following algorithm checks the complete set of collinear triples. For each point $A$ start with empty buckets. For each other point $B$ calculate the cross product of their rows in $\FF_p^3$. Fail if zero. Divide by the first nonzero coordinate, so proportional nonzero products have identical keys. Put $B$ in the bucket indexed by the resulting triple. For each bucket with at least two entries, adjoin $A$ to its contents. Compare this collection of sets with the listed lines of size at least three containing $A$. In the $x=2$ run, omit precisely the closing triple of the projection cycle from the expected collection.

This test is sufficient because the kernel of the cross product, regarded as a linear functional by the coordinate dot product, is the projective line through $A,B$. Thus a third distinct point is collinear with them exactly when it enters the same bucket at $A$. Comparing sets, instead of merely their sizes, checks each declared incidence as well as excluding undeclared ones.

All three runs give the indicated sets at every anchor, with no zero cross products. The table records the counts. The third column counts unordered triples on the lines by summing $\binom{|L|}{3}$, since no pair occurs on two listed lines.
\begin{center}
\begin{tabular}{@{}rrr@{}}
\toprule
$x$ & Lines of size at least three & Collinear triples\\
\midrule
0 & 805 & 14,040,607\\
1 & 805 & 14,040,607\\
2 & 804 & 14,040,606\\
\bottomrule
\end{tabular}
\end{center}
There are $\binom{985}{3}=158,793,820$ candidate triples. The scalar check at $x=2$ distinguishes a nonzero residual from a zero residual, but in one dimension a nonzero residual is already full rank. To see an intermediate rank, take the two scalar configurations with $x=1,2$ as diagonal blocks of a width-two assignment. The six freely chosen shares, the padding parameters and the initial heights agree in both runs. This is therefore the construction with
\[
                 X=\operatorname{diag}(1,2),\qquad
                 X^2-X=\operatorname{diag}(0,2).
\]
The closing triple has rank $2+3=5$ in place of four. Every basis has rank six, and every other subset has exactly its prescribed rank by the line check. Using the runs at $x=0,1$ in the same way yields an exact representation for a noninvertible, nonzero projection. The finite calculation tests diagonal inputs. Preservation of ordered products in the noncommuting case follows from the elimination and direction arguments in the main text.

\phantomsection

\end{document}